\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Pólya's (1954) Drum Conjecture Holds for Every Solid Stacked from Round Disks, Including Every 3D Ellipsoid},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ind}{\mathbf 1}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\pv}{\operatorname{pv}}
\newcommand{\dd}{\,d}
\newcommand{\norm}[1]{\left\lVert #1 \right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\sgn}{sgn}

\title[Pólya's Conjecture for Sets with Parallel Ball Sections]{P\'olya's (1954) Drum Conjecture Holds for Every Solid Stacked from Round Disks, Including Every 3D Ellipsoid}
\author{Dave Goel}

\newcommand{\dist}{\operatorname{dist}}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25649531}{December 26, 2026, 07:45 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/CSDQB.DKBWF}{mathpreprints.org/CSDQB.DKBWF}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
P\'olya conjectured in 1954 that the number of Dirichlet eigenvalues up to any energy is at most the leading term of Weyl's law.
We prove strict inequality at every positive energy for open sets of finite positive volume in dimension two or higher whose sections perpendicular to one fixed direction are single open balls or empty at almost every height.
The centers and radii may vary.
Every three-dimensional ellipsoid admits such a slicing.
We prove a sharp Fourier multiplier inequality on balls and use Blanchi's counting argument to combine the sections.
We also prove the strict bound at every positive energy after sufficient linear stretching.
One long direction suffices for smooth bounded convex bodies in three dimensions and for ellipsoids in every dimension from two onward.
Two long directions suffice for any smooth bounded open set in dimensions three and higher, even with holes.
Here length is measured relative to the smallest singular value of the map.
Combining the two arguments covers every invertible linear image of a sufficiently small smooth perturbation of the three-dimensional ball.
We prove two-term Weyl laws for stretched compact smooth families, and uniformly as frequency times inradius grows for ellipsoids and for convex polytopes with a bounded number of facets.
In three dimensions one index threshold gives strict inequality for all higher eigenvalues of all convex polytopes with a prescribed bound on the number of facets, including all tetrahedra however thin.
We prove strict inequality at every positive energy also for every Cartesian product of at least 16 open sets of finite positive volume, in arbitrary positive dimensions and without any assumption on their shapes or eigenvalues.
For a product of two such sets the strict bound holds once the first is shrunk below an explicit size, if the second has dimension at least two and the integral of the perimeters of its parallel sections in one direction is finite.
The stretch and index thresholds of the stretching and polytope results are qualitative, whereas this two-factor product threshold is explicit.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/CSDQB.DKBWF}{mathpreprints.org/CSDQB.DKBWF} and \href{https://github.com/david44hello/paper_polya_ball_sections/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-26, 07:45 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25649531}{doi:10.5281/zenodo.25649531} (latest \href{https://doi.org/10.5281/zenodo.25649530}{25649530}) \textperiodcentered{} \href{https://github.com/david44hello/paper_polya_ball_sections/tree/v1}{GitHub v1}
\item \textbf{2026-12-26, 09:30 UTC} --- Part~A, first posted as \emph{Every Smooth Convex 3D Body Obeys P\'olya's (1954) Drum Conjecture Once Stretched Far Enough}: \href{https://doi.org/10.5281/zenodo.25652340}{doi:10.5281/zenodo.25652340} \textperiodcentered{} \href{https://github.com/david44hello/paper_polya_stretched_convex_bodies/tree/v1}{GitHub}
\item \textbf{2026-12-26, 21:08 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25667559}{doi:10.5281/zenodo.25667559} \textperiodcentered{} \href{https://github.com/david44hello/paper_polya_ball_sections/tree/v2}{GitHub v2}
\item \textbf{2026-12-27, 07:30 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25678648}{doi:10.5281/zenodo.25678648} \textperiodcentered{} \href{https://github.com/david44hello/paper_polya_ball_sections/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_polya_ball_sections/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

\paragraph{Main results.}
We prove that the number of Dirichlet eigenvalues up to any positive energy lies strictly below the leading term of Weyl's law in three settings.

\noindent\textit{I. Round sections.}
If almost every section perpendicular to one direction is an open ball or empty, the bound holds in every dimension $d\ge2$ for open sets of finite positive volume (Theorem~\ref{th:main}).
In three dimensions this includes every ellipsoid, by the choice of slicing plane in Corollary~\ref{cor:ell}.

\noindent\textit{II. Stretching.}
For a smooth bounded convex body in three dimensions, the bound holds without any roundness assumption on the sections if the ratio of the largest to the smallest singular value of the applied linear map is sufficiently large for that body (Theorem~\ref{B:th:main}).
For $d\ge3$ every smooth bounded open set, including a nonconvex set with holes, qualifies when the second largest singular value divided by the smallest is sufficiently large for that set.
For ellipsoids in $d\ge2$ it suffices that the longest semiaxis divided by the shortest be sufficiently large in terms of dimension alone.
In general dimension Theorem~\ref{B:th:equiv} reduces the corresponding question for smooth convex bodies to a bound on sections.
At a given energy, the sum in that bound adds the square roots of the differences between the energy and each lower eigenvalue of the section.
Theorem~\ref{B:th:poly} gives a uniform two-term Weyl law for convex polytopes with a bounded number of facets.
In three dimensions a single index threshold for each such facet bound gives strict inequality above that index for all these polytopes, including all tetrahedra however thin.
The proofs in I and II give no explicit stretch or index thresholds.

The first two arguments meet in Corollary~\ref{B:cor:stable}.
Every invertible linear image of a sufficiently small smooth perturbation of the three-dimensional ball satisfies the strict bound.
As the stretch grows, we use averages over the sections at bounded frequencies and the second term of Weyl's law at high frequencies.
For maps with smallest singular value one and bounded largest singular value, the images approach ellipsoids as the perturbation tends to zero.
At each fixed positive energy the strict inequality on the ellipsoid leaves room for a small change of shape.

\noindent\textit{III. Cartesian products.}
The bound holds for every Cartesian product of at least 16 open sets of finite positive volume, in arbitrary positive dimensions (Theorem~\ref{N:th:many}).
The factors may have different shapes, dimensions and scales, and they may be disconnected or unbounded.
In particular it holds for the product of 16 or more copies of any one such set.
We do not claim that 16 is the smallest such number.
For two factors the bound holds when the first is thin enough. The condition is explicit, and the second factor needs dimension at least two with the integral of the perimeters of its parallel sections in one direction finite (Theorem~\ref{N:th:thin}).
These results are in Part~B, whose numbers carry the letter~B and which was added in version~3.

Part~A, whose numbers carry the letter A, contains the results of \emph{Every Smooth Convex 3D Body Obeys P\'olya's (1954) Drum Conjecture Once Stretched Far Enough} (first posted December 26, 2026), which this paper replaces.

\paragraph{The counting problem.}
Let $\Omega\subset\R^d$ be open with finite positive volume $|\Omega|$. Write $\lambda_1(\Omega)\le\lambda_2(\Omega)\le\cdots$ for the eigenvalues of its Dirichlet Laplacian, repeated with multiplicity, $N_\Omega(E)=\#\{k:\lambda_k(\Omega)\le E\}$ for their count, and $\omega_d$ for the volume of the unit ball in $\R^d$. The Dirichlet form domain is $H^1_0(\Omega)$, with functions extended by zero. P\'olya conjectured in 1954 that $N_\Omega(E)$ is at most the leading term $\omega_d(2\pi)^{-d}|\Omega|E^{d/2}$ of Weyl's law at every energy $E>0$; see \cite{FLPS,TW} for the history. We prove this, with strict inequality, for sets that are stacked from parallel balls. These sets need not be convex, and the centers of the balls may move from one height to the next.

\begin{theorem}\label{th:main}
Let $d\ge2$ and let $\Omega\subset\R^d$ be open with $0<|\Omega|<\infty$.
Suppose there are orthonormal coordinates $(x,y)\in\R\times\R^{d-1}$ in which
\[
 S_x=\{y:(x,y)\in\Omega\}
\]
is empty or an open Euclidean ball for almost every $x$. Then
\[
 N_\Omega(E)<\frac{\omega_d}{(2\pi)^d}|\Omega|E^{d/2}\qquad (E>0).
\]
Equivalently, $\lambda_k(\Omega)>4\pi^2(k/(\omega_d|\Omega|))^{2/d}$ for every $k\ge1$.
\end{theorem}

In dimension two almost every section must be an interval or empty. In higher dimensions the hypothesis permits a curved path of centers and an arbitrary radius profile compatible with openness and finite volume. An open solid of revolution of finite positive volume qualifies when its nonempty sections perpendicular to the axis are filled balls. Rotational symmetry alone would allow annuli.

\begin{corollary}\label{cor:ell}
Every open ellipsoid in $\R^3$ satisfies the conclusion of Theorem~\ref{th:main}.
More generally, this holds for an open ellipsoid in $\R^d$, $d\ge3$, whose defining positive definite quadratic form has ordered eigenvalues $\alpha_1\le\alpha_2=\dots=\alpha_{d-1}\le\alpha_d$.
\end{corollary}
\begin{proof}
In an orthonormal eigenbasis choose a unit vector in the span of the first and last vectors with quadratic value $\alpha_2$. Adjoin the middle $d-2$ vectors. On their joint span the form is $\alpha_2$ times the squared norm. Every parallel section has this same quadratic part, so completing the square gives a ball or the empty set.
\end{proof}

\paragraph{Known cases.} P\'olya proved the non-strict Dirichlet inequality for tiling domains \cite{P}. Filonov, Levitin, Polterovich and Sher \cite{FLPS} established the strict Dirichlet inequality for Euclidean balls in all dimensions $d\ge2$. Tang and Wang \cite{TW} proved the strict inequality for bounded simply connected planar domains. A bounded connected open planar set whose sections in one fixed direction are all intervals or empty is simply connected, so in the plane Theorem~\ref{th:main} adds little to \cite{TW}. Its main new cases are in dimensions $d\ge3$. For every open set of finite positive volume, Blanchi \cite[Theorem~2]{B} proved a lower bound for $\lambda_k(\Omega)$ with a constant below the conjectured one, namely $0.9522395$ times it for $d=2$ and $0.9224807$ times it for $d=3$. We reach the conjectured constant, for a smaller class of sets.

\paragraph{What we take from Blanchi, and what is new.} In Sections~1--5 the question is how to handle changing sections without separating the Dirichlet eigenfunctions of $\Omega$. We use the Fourier approximation and unitary phase count of Blanchi \cite[Lemma~4 and proof of Proposition~5]{B}, and Section~\ref{sec:count} follows his proof. His Proposition~5 assumes a common estimate on every bounded open section. In one transverse dimension the interval tests in \cite[proof of Proposition~6]{B} force any nonnegative multiplier satisfying his hypotheses to dominate the semicircle $(1-q^2)_+^{1/2}$ almost everywhere, where $q=|\xi|$ is the absolute frequency and $t_+=\max(t,0)$. The same proposition rules out this multiplier on all sections taken together, by testing two disjoint intervals. Our argument for ball sections adds two steps. First, we prove the estimate with this sharp multiplier, and with strict inequality, when the section is a ball in any dimension (Theorem~\ref{th:ball}). Sections~\ref{sec:variation} to~\ref{sec:odd} contain the proof. Second, we adapt his counting argument so that it uses only the sections present in $\Omega$ and keeps the strict inequality, also when $\Omega$ is unbounded.

\paragraph{The estimate on balls.} Use the unitary Fourier transform with phase $e^{-iy\cdot\xi}$. For $a\ge0$ let $B_a$ on $L^2(\R^n)$ have multiplier $m_a(\xi)=(a^2-|\xi|^2)_+^{1/2}$. At $a=1$ our estimate is the strict version of Blanchi's section inequality on balls, with the semicircle replaced in higher dimensions by the hemisphere.
\begin{theorem}\label{th:ball}
For every $n\ge1$, every open ball $S\subset\R^n$, $a\ge0$ and $0\ne v\in H^1_0(S)$,
\begin{equation}\label{eq:energy}
 \mathcal E_a(v):=\norm{\nabla v}_2^2-a^2\norm{v}_2^2+
                  \norm{\ind_S B_av}_2^2>0 .
\end{equation}
Equivalently, by Plancherel,
\[
 \int_{S^c}|B_av|^2\dd y
 <\int_{|\xi|>a}(|\xi|^2-a^2)|\widehat v(\xi)|^2\dd\xi .
\]
\end{theorem}

The coefficient of the last term in \eqref{eq:energy} cannot be decreased uniformly in $a$. For fixed $v$ in any given sector we have $B_av/a\to v$ in $L^2$ by dominated convergence as $a\to\infty$. Dividing by $a^2$ proves the assertion.

During the preparation and submission of this manuscript, we learned that Perreault \cite{Per3,Per4,PerO3,PerO4} had also proved P\'olya's bound for spheroids, the ellipsoids whose axes are all equal except one, in dimensions three and four. We found our proof independently. It follows a different route and goes much further. This paper proves the bound for every ellipsoid in dimension three, and in every dimension for every solid stacked from round balls. All the spheroids above are among these solids.

In detail, Perreault proves the non-strict Dirichlet P\'olya inequality for every prolate spheroid \cite{Per3,Per4} and for every oblate one \cite{PerO3,PerO4}, by separating variables in spheroidal coordinates and completing the proofs with certified numerical estimates. Theorem~\ref{th:main} gives the strict inequality at every positive energy, in every dimension from two up, for every open set of finite positive volume for which almost every section perpendicular to one fixed direction is empty or a single ball. Corollary~\ref{cor:ell} applies it to ellipsoids whose three axes may all have different lengths. Our proof uses a Fourier multiplier on each of the balls and a phase count, and no computer-assisted estimates.

During the preparation and submission of Part~B, we learned that Perreault \cite{NPer}, and later Wu and Peng \cite{NWP}, had also proved P\'olya's bound for high Cartesian powers of a fixed set. Our proof uses none of their results and follows a different route. For Dirichlet eigenvalues our theorem goes much further. Sixteen factors suffice for every set, the factors need not be copies of one another, and nothing is assumed about their boundaries.

In detail, Perreault \cite[Theorem~2 and Corollary~2]{NPer} considers a bounded open set with Lipschitz boundary in dimension $d\ge2$, and assumes that at every energy $E$ its Dirichlet count exceeds the Weyl term by at most a constant times $E^{(d-1)/2}$. Then all sufficiently high Cartesian powers of the set satisfy the non-strict Dirichlet inequality at every energy. The same holds for the product of such a power with one further bounded open set. Wu and Peng \cite[Corollary~4.2]{NWP} show that every bounded open set with Lipschitz boundary in these dimensions satisfies this assumption. They also deduce the Neumann inequality for high powers from another theorem of Perreault. In both papers the number of factors needed may depend on the set, and neither computes it. Theorem~\ref{N:th:many} gives the strict Dirichlet inequality for every product of at least 16 open sets of finite positive volume, together with a lower bound for the gap. The factors may be one-dimensional. We prove nothing about Neumann eigenvalues.

\section{One function for the two variations}\label{sec:variation}

Translate $S$ to the ball of radius $R>0$ centered at the origin. We first reduce \eqref{eq:energy} to real radial functions in arbitrary integer dimension $m\ge1$. Indeed, the form splits into real and imaginary parts and then into orthogonal spherical harmonics. A normalized harmonic of degree $\ell$ times a profile $V(r)$ corresponds to the normalized constant harmonic times $r^{-\ell}V(r)$ in dimension $m=n+2\ell$. This map is isometric in the radial measures and intertwines multiplication by every radial cutoff. To check the Fourier side, the usual spherical harmonic Fourier formula gives the transformed profile at $q>0$ as
\[
 (-i)^\ell q^{1-n/2}
 \int_0^\infty J_{\ell+n/2-1}(qr)V(r)r^{n/2}\dd r .
\]
Multiplication by $q^{-\ell}$ gives the radial formula in dimension $m$ up to the constant phase. The identity holds first for smooth profiles supported away from zero and then in $L^2$ by density. For $n=1$ the two harmonics are even and odd ($\ell=0,1$), giving the same formula by the cosine and sine transforms. Thus the map preserves the gradient norm by Plancherel and intertwines $B_a$. Whole-space $H^1$ functions supported in the closed ball belong to $H^1_0$ on the ball, as one sees by contracting their support slightly and mollifying. This proves the reduction, including strictness since at least one component of a nonzero function is nonzero.

Fix $m$ and set $\nu=m/2-1$. On the radial $L^2$ unit sphere in $H^1_0(S)$ in dimension $m$, the minimum of $\mathcal E_a$ is attained. Indeed $\norm{\nabla v}_2^2\le\mathcal E_a(v)+a^2$ on this sphere, so a minimizing sequence is bounded in $H^1_0$. Compact embedding into $L^2$ and weak lower semicontinuity give attainment. The minimum depends continuously on $a$ since $\norm{m_a-m_b}_\infty\le |a^2-b^2|^{1/2}$. At zero it is positive by the Dirichlet Poincar\'e inequality. If \eqref{eq:energy} failed, there would be a positive $a$ with minimum zero. By dilating space by $a$ and relabeling the radius, take $a=1$ at this zero.

Let $v$ be a real radial minimizer and set $z=\ind_S B_1v$. The pair is stationary in the full real radial space $H^1_0(S)\times L^2(S)$ for
\[
 \mathcal L(v,z)=\norm{\nabla v}_2^2-\norm v_2^2+
                  2\ip{B_1v}{z}-\norm z_2^2 .
\]
Indeed the maximum in $z$ gives $\mathcal E_1(v)$ and the zero minimum makes the Lagrange multiplier for the norm constraint zero. Write $\widehat v(\xi)=F(q^2)$ and $\widehat z(\xi)=G(q^2)$ with $q=|\xi|$. Both $F,G$ are entire, by evenness of the Fourier transforms on a line and compact support. They are real on the real axis. Form the entire function
\[
 P(w)=G(1-w^2)+w F(1-w^2).
\]
With $\sigma_{m-1}$ the surface area of the unit sphere, polar integration gives
\begin{equation}\label{eq:split}
 \frac{-\mathcal L(v,z)}{\sigma_{m-1}}=
 \int_0^\infty k(1+k^2)^\nu\operatorname{Re}\big(P(ik)^2\big)\dd k
 +\int_0^1 t(1-t^2)^\nu P(-t)^2\dd t .
\end{equation}
When $m=1$, radial means even and $\sigma_0=2$. In all cases $q^{m-1}\dd q=(q^2)^\nu q\dd q$. Above the cutoff set $q^2=1+k^2$ and use $G^2-k^2 F^2=\operatorname{Re}((G+ikF)^2)$. Below it set $q^2=1-t^2$ and use $(G-tF)^2$.

\begin{lemma}\label{lem:pw}
For the real radial pair $v,z$ above, there is a real $f\in H^{\nu+1/2}(\R)$ supported in $[-R,R]$ such that
\[
 P(w)=\int_{-R}^R e^{wr}f(r)\dd r\qquad(w\in\C).
\]
Moreover, each real $\eta\in C^\infty_c(-R,R)$ can replace $f$ in this formula to give the transform of an admissible variation of the pair.
\end{lemma}
\begin{proof}
We use the support form of the Paley--Wiener theorem. An entire Fourier transform with a bound $C(1+|\zeta|)^N e^{b|\operatorname{Im}\zeta|}$ has inverse supported in the closed ball of radius $b$. For this direction, one may pair the inverse with a compactly supported smooth test in the region where $x\cdot e>b+\epsilon$ for a unit vector $e$, and move the inversion contour by $i\tau e$. Integration by parts in the test gives arbitrary real-frequency decay at the cost of a polynomial in $\tau$, with exponential factor $e^{-(b+\epsilon)\tau}$. The integral tends to zero. Such half-spaces cover the complement of the ball.

Since $|\operatorname{Im}\sqrt{1-w^2}|\le|\operatorname{Re} w|$ by squaring, we have
$|P(w)|\le C(1+|w|)e^{R|\operatorname{Re} w|}$. Apply the support result to $\widehat f(k)=(2\pi)^{-1/2}P(-ik)$. On the real $k$-axis,
\[
 |P(ik)|^2=G(1+k^2)^2+k^2F(1+k^2)^2.
\]
Integration with weight $k(1+k^2)^\nu$ for $k\ge1$ is finite by Plancherel for $z$ and $\nabla v$, and this weight is comparable to $(1+k^2)^{\nu+1/2}$ there. Boundedness on compact sets and conjugate symmetry now give the claimed real Sobolev function. Analytic continuation gives the formula for all $w$.

Conversely, if $\supp\eta\subset[-b,b]$, $b<R$, take the variations of $G$ and $F$, at the argument $\zeta\cdot\zeta$, to be
\[
 \int\cosh(wr)\eta(r)\dd r,\qquad
 \int\frac{\sinh(wr)}{w}\eta(r)\dd r,\qquad
 w^2=1-\zeta\cdot\zeta .
\]
The dot product is bilinear. The even series in $w$ give entire functions of $\zeta\in\C^m$. Since
\[
 |\operatorname{Re} w|^2
 =\tfrac12(|1-\zeta\cdot\zeta|+\operatorname{Re}(1-\zeta\cdot\zeta))
 \le 1+|\operatorname{Im}\zeta|^2,
\]
both satisfy the support bound with radius $b$, using $\sinh(wr)/w=\int_0^r\cosh(wt)\dd t$. On real frequencies they are real and radial and decay faster than all powers by integration by parts. Their inverses are therefore smooth and supported in the closed ball of radius $b$.
\end{proof}

Define the real distribution on the line
\begin{equation}\label{eq:kernel}
 K_\nu(u)=
 \int_0^\infty k(1+k^2)^\nu\cos(ku)\dd k+
 \int_0^1 t(1-t^2)^\nu e^{-tu}\dd t .
\end{equation}
The first integral is interpreted on smooth compactly supported tests by taking the cosine transform first. The second is smooth. Polarizing \eqref{eq:split} against the variations of Lemma~\ref{lem:pw} gives $\ip{K_\nu}{f*\eta}=0$. The convolution is smooth and compactly supported. Equivalently,
\begin{equation}\label{eq:stationary}
 (K_\nu*\check f)(s)=0\quad(-R<s<R),\qquad \check f(s)=f(-s).
\end{equation}
The reflection occurs because the square in \eqref{eq:split} produces $s+r$ in the kernel. We show that this equation forces $f=0$. The odd part of $P$ would then imply $F=0$, contradicting the choice of $v$.

\section{Even transverse dimensions and arcsine moments}\label{sec:even}

Let $\nu\ge0$ be an integer, write $D$ for differentiation, and let $C=\pv(1/u)$. We claim
\begin{equation}\label{eq:evenkernel}
 K_\nu=D(1-D^2)^\nu(e^{-u}C).
\end{equation}
Indeed, the Abel limit of $\int_0^\infty e^{-\epsilon k}\sin(ku)\dd k=u/(\epsilon^2+u^2)$ is $C$. Also $e^{-u}C=C-\int_0^1 e^{-tu}\dd t$. Applying the indicated derivatives recovers both integrals of \eqref{eq:kernel} as distributions, including at zero.

Put $g(s)=e^s f(-s)$ and $b=D^\nu g$. Denote by $H$ convolution with $C/\pi$. This is the Hilbert transform on the line, with symbol $-i\sgn(k)$. Pulling $e^{-s}$ out of the convolution in \eqref{eq:stationary} replaces $D$ by $D-1$ in \eqref{eq:evenkernel}. Since $1-(D-1)^2=D(2-D)$ we get
\[
 (D-1)(2-D)^\nu h=0\quad\hbox{on }(-R,R),\qquad h=Hb .
\]
In particular $h(s)=c e^s+e^{2s}p(s)$ there, where $\deg p<\nu$ and $p=0$ if $\nu=0$. This follows also for distributional solutions by solving successive first-order equations.

We give the moment argument with the endpoint regularity explicit. Both $b$ and $h$ lie in $H^{1/2}(\R)\subset L^4(\R)$, by Lemma~\ref{lem:pw} and the Hilbert transform symbol. The exponential multiplying the reflected input can be cut off smoothly outside a neighborhood of its compact support. For example, H\"older applied to $(1+k^2)^{1/4}\widehat b$ and $(1+k^2)^{-1/4}$ gives $\widehat b\in L^{4/3}$, and Fourier interpolation gives the embedding. Set
\[
 A(x)=\frac{1}{\sqrt{R^2-x^2}}\quad\text{on }(-R,R),\qquad A=0\text{ elsewhere}.
\]
For $j\ge0$ define the polynomial
\[
 Q_j(s)=-\frac1\pi\sum_{i=0}^{j-1}s^{j-1-i}\int x^i A(x)\dd x .
\]
Then $Q_0=0$, and $Q_j$ has leading term $-s^{j-1}$ for $j\ge1$. We have
\begin{equation}\label{eq:moment}
 \int h(x)x^j A(x)\dd x=-\int_{-R}^R b(s)Q_j(s)\dd s .
\end{equation}
To see this, regularize $H$ by the odd kernel $u/(\pi(u^2+\epsilon^2))$. Its symbol is $-i\sgn(k)e^{-\epsilon |k|}$, so the regularizations of $h$ converge in $H^{1/2}$ and in $L^4$. This suffices on the left since $x^j A\in L^{4/3}$. On moving the kernel to the other factor by oddness, use
\[
 \frac{1}{\pi}\int\frac{x^j A(x)}{z-x}\dd x
 =\frac{z^j}{\sqrt{z^2-R^2}}+Q_j(z),\qquad z=s+i\epsilon ,
\]
with the root asymptotic to $z$. The case $j=0$ follows by $x=R\cos\theta$ and the tangent half-angle substitution, and the rest by polynomial division. The real part tends to $Q_j(s)$ in the open interval. For $0<\epsilon\le1$ it is bounded there by a constant times $1+A(s)$ since $|z-R||z+R|\ge R^2-s^2$. This proves \eqref{eq:moment} by dominated convergence.

The first $\nu$ moments of $b$ vanish by integration by parts on the line, since $g$ has compact support. Thus \eqref{eq:moment} annihilates $h$ against $x^j A$ for $0\le j\le\nu$. A nonzero $e^{-2s}h(s)=ce^{-s}+p(s)$ has at most $\nu$ distinct zeros in the interval by Rolle's theorem, differentiating $\nu$ times when $c\ne0$. A polynomial of degree at most $\nu$ with simple roots at the sign changes of $h$ and no other roots would give a nonzero integral of fixed sign, a contradiction. Therefore $h=0$ there. Now \eqref{eq:moment} for all $j\ge1$ makes $b$ orthogonal to every polynomial, hence zero by density. Compact support gives $g=0$ and $f=0$, as required.

\section{Odd transverse dimensions and a one-sided convolution}\label{sec:odd}

Here $L=\nu+1/2$ is a nonnegative integer, and $f\in H^L(\R)$. By \eqref{eq:kernel} we have $K_\nu=(1-D^2)^L K_{-1/2}$. The base kernel, reflected and divided by $\pi$, is
\begin{equation}\label{eq:causal}
 J(x):=\pi^{-1}K_{-1/2}(-x)
 =\delta_0+\ind_{\{x>0\}}\frac2\pi\int_0^1
                  \frac{t\sinh(tx)}{\sqrt{1-t^2}}\dd t .
\end{equation}
For $k>0$ the elementary substitution $t=\sin\theta$ followed by $\tan\theta$ gives
\[
 \frac{k}{\sqrt{1+k^2}}=\frac2\pi\int_0^1
                 \frac{k^2}{k^2+t^2}\frac{\dd t}{\sqrt{1-t^2}} .
\]
In the cosine integral, $k^2/(k^2+t^2)$ yields $\pi\delta_0-(\pi t/2)e^{-t|x|}$ by Fourier inversion. The interchange on compact smooth tests is justified by the integrable cosine transform of the test and the bound one on the rational function. The low-frequency term of \eqref{eq:kernel} cancels the exponential tail on $x<0$ and gives \eqref{eq:causal} on $x>0$. The Laplace transform of $J$ is
\begin{equation}\label{eq:lap}
 1+\frac2\pi\int_0^1\frac{t^2}{p^2-t^2}\frac{\dd t}{\sqrt{1-t^2}}
 =\frac p{\sqrt{p^2-1}}\qquad(p>1)
\end{equation}
by the same substitutions.

Write $T=2R$ and $u(x)=f(x-R)$, supported in $[0,T]$. Substituting $s=R-x$ in \eqref{eq:stationary} gives
\[
 U=(D^2-1)^L(J*u)=0\quad\text{on }(0,T).
\]
For $L=0$ this forces $u=0$ there. Indeed the tail of $J$ in \eqref{eq:causal} is bounded on $[0,T]$, so $|u(x)|\le C_T\int_0^x|u(y)|\dd y$ almost everywhere. This is the even sector of the one-dimensional interval.

Suppose $L\ge1$. The support of $U$ is in $[0,\infty)$ and $U$ lies locally in $H^{-L}$ since $J*u$ is locally in $H^L$ (truncate the locally integrable tail before convolving on any compact interval). Consequently
\begin{equation}\label{eq:point}
 U=\sum_{a=0}^{L-1}c_a D^a\delta_0+U_T,\qquad \supp U_T\subset[T,\infty).
\end{equation}
Indeed, localizing near zero gives a distribution supported at one point, hence a finite sum of delta derivatives. Its Fourier polynomial must have degree less than $L$ for the $H^{-L}$ norm to be finite.

Define functions supported on the positive half-line by
\[
 \phi_\pm(x)=\frac{e^{\pm x} x^{L-3/2}}{\Gamma(L-1/2)}
 \quad (x>0),\qquad \phi_\pm(x)=0\quad (x\le0),
 \qquad g=\phi_+*\ind_{(0,\infty)}*\phi_- .
\]
The Laplace transform of $g$ is $1/[p(p^2-1)^{L-1/2}]$. Thus $g*(D^2-1)^LJ=\delta_0$ by \eqref{eq:lap}. These convolutions are well defined by support on the right half-line. The transform identity determines them uniquely by analytic continuation and Fourier inversion after exponential damping. Convolution of \eqref{eq:point} with $g$ yields
\[
 u=\sum_{a=0}^{L-1} c_a g^{(a)}\quad\text{on }(0,T).
\]
Since $u\in H^L(\R)$ vanishes to the right of $T$, its continuous derivatives of orders $0,\dots,L-1$ vanish at $T$. It remains to prove the following determinant assertion.

\begin{lemma}\label{lem:det}
For $L\ge1$ and $T>0$,
\[
 (-1)^{L(L-1)/2}\det[g^{(a+b)}(T)]_{a,b=0}^{L-1}>0 .
\]
\end{lemma}
\begin{proof}
Move $a$ derivatives to $\phi_+$ and $b$ to $\phi_-$. The smallest resulting power at zero is $-1/2$, and all earlier powers are positive when a further derivative is taken. Thus no boundary distributions appear, and
\[
 g^{(a+b)}(T)=\int_0^T\int_0^T\phi_+^{(a)}(T-x)
                  \ind_{\{x>y\}}\,\phi_-^{(b)}(y)\dd y\dd x .
\]
These expressions are continuous for $T>0$ by rescaling the variables by $T$ and using integrable endpoint bounds. Expand the determinant and symmetrize in each set of variables (the continuous Cauchy--Binet identity). The result is the integral over $0<x_1<\dots<x_L<T$ and $0<y_1<\dots<y_L<T$ of
\[
 \det[\phi_+^{(a)}(T-x_i)]_{a,i}
 \det[\ind_{\{x_i>y_j\}}]_{i,j}
 \det[\phi_-^{(b)}(y_j)]_{j,b}.
\]
Here $i,j$ run from $1$ to $L$ and $a,b$ from $0$ to $L-1$. Each expanded term is absolutely integrable. The middle determinant vanishes unless its nested rows contain exactly $1,\dots,L$ ones in order. It equals one on $0<y_1<x_1<\dots<y_L<x_L<T$.

For $t>0$, the ratio $\phi_\pm^{(a)}(t)/\phi_\pm(t)$ is a polynomial of degree $a$ in $1/t$ with positive leading coefficient $\prod_{j=0}^{a-1}(L-3/2-j)$. Hence, after removing positive factors, the outer determinants are Vandermonde determinants in $1/(T-x_i)$ and $1/y_j$. The former variables increase, the latter decrease. The product has the asserted sign wherever the middle determinant is one.
\end{proof}

The traces at $T$ now force all $c_a=0$. Thus $u$ vanishes almost everywhere, which finishes the proof of Theorem~\ref{th:ball}.

\section{From sections to the strict counting bound}\label{sec:count}

The phase count and its proof below follow Blanchi \cite[Lemma~4]{B}. We also use his regularization of the matrix, Fourier approximation, trace estimate and compactness argument \cite[pp.~4--5, following Lemma~4 and in the proof of Proposition~5]{B}. To retain strictness on an unbounded set we first secure a positive margin on a finite-dimensional space, then restrict the output to a bounded box.

\begin{lemma}\label{lem:phase}
Let $I$ be a bounded interval and let $G$ be a bounded measurable real symmetric $r\times r$ matrix on $I$ with $G\ge\epsilon I_r$ for some $\epsilon>0$. If a subspace of $H^1_0(I;\R^r)$ satisfies
\[
 \int_I W'{}^T G^{-1}W'\dd x\le \int_I W^T G W\dd x
\]
for all its elements, its dimension is at most $\pi^{-1}\int_I\tr G\dd x$.
\end{lemma}
\begin{proof}
The compact embedding into $L^2$ and the variational principle bound the dimension by the number, with multiplicity, of $s\in(0,1]$ for which
$-(G^{-1}W')'=s^2GW$ has a Dirichlet solution other than zero. Put $Z=G^{-1}W'/s$. Then $Z+iW$ evolves by $U'=isGU$, where the fundamental matrix $U$ starts at the identity. Write $V(s)$ for its terminal value. Both $U$ and $V$ are unitary and analytic in real $s$, by the equation and the iterated integral series. For real initial data $z=Z(\inf I)$ the terminal condition means $Vz$ is real, equivalently $V^TVz=z$. Indeed $V^T\overline V=I_r$. The eigenspace of the symmetric unitary $V^TV$ at one is invariant under conjugation, so its complex dimension is the real multiplicity required.

Differentiation in $s$ gives
\[
 -iV^*\partial_s V=\int_I U(x,s)^*G(x)U(x,s)\dd x>0 .
\]
The same positivity holds for $V^T$, since its generator is the transpose of $-i(\partial_s V)V^*$, and then for $V^TV$ by the product rule. Thus the eigenangles of $V^TV$ lift from zero to strictly increasing functions of $s$. For detail, locally choose a logarithm off a cut avoiding the spectrum. Rellich's theorem for analytic Hermitian matrices gives local analytic angles and orthonormal eigenvectors. Differentiation along an eigenvector gives the expectation of the positive generator as angle derivative, including at coincidences. Match the branches on successive intervals, adding multiples of $2\pi$ for continuity. Their sum at $s=1$ is $2\int_I\tr G\dd x$ by the determinant equation. Each return to one costs $2\pi$ of this sum, which proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Scale $\Omega$ by $\sqrt E$ to reduce to $E=1$. The Dirichlet embedding is compact even for unbounded $\Omega$ of finite measure. Indeed, the zero extensions of a bounded set in $H^1_0$ are bounded in some $L^p$, $p>2$, by Sobolev embedding. H\"older's inequality gives uniformly small $L^2$ tails, and local compactness applies. Put $M=N_\Omega(1)$. The result is immediate if $M=0$. Otherwise take the span of the real eigenfunctions with eigenvalues at most one.

For any nonzero $u$ in this space, the variational inequality and Theorem~\ref{th:ball} give
\begin{equation}\label{eq:margin}
 \norm{\partial_x u}_2^2
 \le \norm u_2^2-\norm{\nabla_y u}_2^2
 < \norm{\ind_\Omega B_1u}_2^2 ,
\end{equation}
where $B_1$ acts in $y$. Indeed $u(x,\cdot)\in H^1_0(S_x)$ almost everywhere since approximation in $H^1_0(\Omega)$ by functions in $C_c^\infty(\Omega)$ gives convergence in $L^2_x H^1_y$ after zero extension, hence convergence in $H^1_y$ for almost every $x$ along a subsequence. A set of heights of positive measure has nonzero slices of $u$.

The strict comparison of the two outer norms in \eqref{eq:margin} persists on an $M$-dimensional subspace $X\subset C^\infty_c(\Omega)$ by compactness of the unit sphere in the spectral space and approximation of a basis in $H^1$. Choose a bounded interval $I$ and a bounded box $Y$ containing all these supports in $I\times Y$. Enlarge $Y$ so that $\norm{\ind_{\Omega\cap(I\times Y)}B_1u}_2>\norm{\partial_x u}_2$ still holds on $X\setminus\{0\}$. This uses only $L^2$ convergence for a finite basis and the fact that $B_1$ does not enlarge $x$-support.

As in \cite[proof of Proposition~5]{B}, approximate the convolution kernel uniformly on $Y-Y$ by a finite sum $\sum_j a_j\cos(q_j\cdot(y-y'))$ with $a_j>0$ and
\[
 \sum_j a_j=b=(2\pi)^{-(d-1)}\int_{\R^{d-1}}m_1(\xi)\dd\xi
 =\frac{\pi\omega_d}{(2\pi)^d}.
\]
Partition the frequency ball finely and use the exact masses of its cells. The last equality integrates the upper hemisphere height over its base. Put $F(y)=(\sqrt{a_j}\cos(q_j\cdot y),\sqrt{a_j}\sin(q_j\cdot y))_j$ as a column of length $r$ and set
\[
 W(x)=\int_Y F(y)u(x,y)\dd y,\qquad
 G(x)=\int_{S_x\cap Y}F(y)F(y)^T\dd y.
\]
The approximate output is $F(y)^TW(x)$, and a kernel error $\delta$ costs at most $\delta |Y|\norm u_2$ in $L^2(I\times Y)$. Thus by choosing the approximation sufficiently fine and using the finite-dimensional strict margin, there is a $\gamma>1$ such that
\[
 \int_I W^TGW\dd x \ge \gamma^2\norm{\partial_x u}_2^2\qquad(u\in X).
\]
Thus $u\mapsto W\in H^1_0(I;\R^r)$ is injective, since $W=0$ forces $\partial_x u=0$ and $u$ has compact support. For each $v\in\R^r$, Cauchy--Schwarz gives $|v^TW'|^2\le(v^TGv)\norm{\partial_x u(x,\cdot)}_2^2$ since the derivative vanishes off the section. Apply Lemma~\ref{lem:phase} to $G_\epsilon=G/\gamma+\epsilon I_r$. By the last pointwise bound and duality,
\[
 \int_I W'{}^TG_\epsilon^{-1}W'\dd x
 \le \gamma\norm{\partial_x u}_2^2\le\int_I W^T G_\epsilon W\dd x .
\]
With the box, rank and $\gamma$ now fixed, letting $\epsilon\downarrow0$ and using $\tr G=b|S_x\cap Y|$ proves
\[
 M\le\frac{b}{\pi\gamma}|\Omega\cap(I\times Y)|
 <\frac{\omega_d}{(2\pi)^d}|\Omega|.
\]
This proves the strict bound, including eigenvalues at the cutoff.
\end{proof}

The counting step uses the ball assumption only in \eqref{eq:margin}. Whether \eqref{eq:energy} holds for every bounded convex section in higher transverse dimensions remains a separate question.

\par\bigskip\bigskip
\phantomsection\addcontentsline{toc}{section}{Part A. Stretched bodies}
{\centering\Large\bfseries Part A. Stretched bodies\par}\bigskip
\setcounter{section}{0}\setcounter{theorem}{0}\setcounter{equation}{0}
\renewcommand{\thesection}{A\arabic{section}}\renewcommand{\theHsection}{A\arabic{section}}

\section{Stretching and the second term of Weyl's law}

\paragraph{Counting convention.}
In Sections~1--5 the argument of the count is the energy $E$.
Throughout Part~A we use frequency $k$ as the argument, so $N_D(k)$ here counts eigenvalues through $E=k^2$.
Both conventions include equality.
Thus $k$, an eigenvalue index in Section~1, is now a frequency.
In Sections~1--5 the section $S_x$ is taken at fixed $x$.
In the stretching argument the section $V_y$ is taken at fixed $y$, where $y$ lists the coordinates along the long directions.

The Dirichlet bound is known for domains that tile space \cite{P}, for balls in every dimension \cite{FLPS}, for all bounded simply connected planar domains \cite{TW}, and for sufficiently stretched piecewise smooth Lipschitz planar domains, also with holes \cite{Bl}.
Theorem~\ref{th:main} gives the bound for sets with parallel ball sections. For general convex bodies in three dimensions it is open. We prove it for those that are smooth and stretched far enough, at all energies. For tetrahedra, and more generally for convex polytopes in three dimensions with a bounded number of facets, we prove it for all eigenvalues beyond one common index, however thin or sharp they are.

The idea is that a body with a long direction looks like a cylinder at most places. At bounded frequency, measured against the shortest direction, its eigenvalue count is therefore governed by an average over the sections across the long directions. For a single long direction in the three-dimensional convex case these are planar convex sets. Tang and Wang \cite{TW} have proved the inequality for them, and integration along the long direction leaves room to spare. At high frequency the room comes from the second term of Weyl's law, which is negative and proportional to the surface area. The main work is to control this second term uniformly in the shape, however fast the frequency grows compared with the stretch. Here the long direction helps again. In a cylinder almost no billiard path returns to its starting point with its starting direction, and such returns are what could spoil the second term. For polytopes we also show that the edges contribute little, uniformly when facets shrink or merge.

Write $\lambda_j(U)$ for the Dirichlet Laplacian eigenvalues of a nonempty bounded open set $U$ in any positive dimension, ordered nondecreasingly and repeated with multiplicity. Put $t_+=\max(t,0)$. Let $d\ge2$ and take frequencies $k>0$ throughout. For a nonempty bounded open set $D\subset\R^d$, let $N_D(k)$ count the eigenvalues of its Dirichlet Laplacian at most $k^2$, including multiplicity. Put $c_j=\omega_j/(2\pi)^j$, where $\omega_j$ is the volume of the unit ball in $\R^j$. P\'olya's Dirichlet conjecture asks for $N_D(k)\le c_d |D|k^d$ for all $k>0$. Strict Dirichlet P\'olya is the same statement with $<$ in place of $\le$. Equivalently, $\lambda_j(D)>(j/(c_d|D|))^{2/d}$ for all $j\ge1$.

We study $D=A\Omega$ for an invertible linear map with singular values $0<s_1\le\cdots\le s_d$. Throughout, a smooth set is a nonempty bounded open set with compact $C^\infty$ boundary, locally on one side of the boundary. It need not be connected. Smooth convergence means that the boundaries are normal graphs over the limit boundary with convergence in every derivative, with matching interior sides and no extra components. We allow nonempty compact families in this topology. In particular we can take all rotations and reflections of a single smooth set.

\begin{itemize}
\item In three dimensions we prove the strict inequality for smooth convex bodies under a sufficiently large stretch in an arbitrary direction. In higher dimensions a second long direction allows arbitrary smooth sets.
\item We prove a uniform two-term asymptotic on stretching families and on all ellipsoids. It controls frequencies arbitrarily large compared with the stretch.
\item For convex polytopes in three dimensions we obtain one index threshold for each bound on the number of facets.
\item We identify the remaining obstruction for one long direction in higher dimensions as a sharp spectral inequality on sections.
\end{itemize}

\begin{theorem}\label{B:th:main}
For each of the following classes there are $L<\infty$ and $\varepsilon>0$ such that at every $k>0$,
\begin{equation}\label{B:eq:main}
 N_{A\Omega}(k)\le c_d |A\Omega|k^d
            -\varepsilon\,\frac{|A\Omega|k^d}{1+s_1 k}.
\end{equation}
\begin{enumerate}
\item $d\ge3$, $\Omega$ in a compact family of smooth sets, and $s_{d-1}/s_1\ge L$.
\item $d=3$, $\Omega$ in a compact family of smooth convex sets, and $s_d/s_1\ge L$.
\item $d=2$, $\Omega$ in a compact family of smooth sets, and $s_d/s_1\ge L$.
\item $d\ge2$, $\Omega$ the unit ball, and $s_d/s_1\ge L$.
\end{enumerate}
The constants may depend on the dimension and the indicated family. In the last case they depend only on the dimension.
\end{theorem}

The last assertion concerns ellipsoids with sufficiently large ratio of longest to shortest semiaxis. It puts no condition on the intermediate axes. We obtain no numerical thresholds. By scaling $A$ and $k$ inversely we shall often arrange $s_1=1$.

\begin{theorem}\label{B:th:joint}
For smooth $\Omega$ in a compact family, $D=A\Omega$, normalized by $s_1=1$, one has
\begin{equation}\label{B:eq:joint}
 N_D(k)=c_d |D| k^d-\tfrac14 c_{d-1}|\partial D|k^{d-1}
                    +o(|D|k^{d-1})\qquad(k\to\infty,\ s_d\to\infty)
\end{equation}
uniformly, with no condition relating the two limits. The boundary measure is surface area.
\end{theorem}
\begin{theorem}\label{B:th:ellweyl}
For ellipsoids with shortest semiaxis one, \eqref{B:eq:joint} holds uniformly as $k\to\infty$ alone.
\end{theorem}

The distinction between the two statements matters. In the stretching limit typical local models have at least one translation direction. Almost every ray then fails to return in phase space. Without stretching there is a separate issue of periodic rays. Peng and Wu \cite[Theorem~A]{PW} state a null-set result for all smooth bounded Euclidean domains, using the regular return theorem from their companion preprint. Our argument for ellipsoids checks the required property directly.

\begin{theorem}\label{B:th:equiv}
For fixed $d\ge2$ the following assertions are equivalent.
\begin{enumerate}
\item For every nonempty bounded open convex $U\subset\R^{d-1}$ and $k>0$,
\begin{equation}\label{B:eq:riesz}
 c_1\sum_j (k^2-\lambda_j(U))_+^{1/2}\le c_d |U|k^d .
\end{equation}
\item Every fixed smooth convex $\Omega\subset\R^d$ satisfies strict Dirichlet P\'olya at all energies on $A\Omega$ whenever $s_d/s_1$ is sufficiently large depending on $\Omega$.
\item Inequality \eqref{B:eq:main} holds for $s_d/s_1\ge L$ with $L,\varepsilon$ uniform on any given compact family of smooth convex sets in $\R^d$.
\end{enumerate}
\end{theorem}

We use convexity in the ordinary sense, allowing flat faces. In particular the implication from the non-strict bound \eqref{B:eq:riesz} to a strict inequality needs a separate argument when the supporting face of the closure has positive $(d-1)$-dimensional measure.

We also obtain a uniform result for polytopes, allowing facets to
shrink or merge and angles to degenerate. A polytope below means the
open interior of a bounded full-dimensional convex polytope.
Write $r(D)$ for the inradius.

\begin{theorem}\label{B:th:poly}
Fix $d\ge2$ and an integer $M\ge d+1$. For polytopes $D\subset\R^d$
with at most $M$ facets,
\begin{equation}\label{B:eq:polyweyl}
 N_D(k)=c_d|D|k^d-\tfrac14 c_{d-1}|\partial D|k^{d-1}
          +o(|\partial D|k^{d-1})
 \qquad\text{as } k r(D)\to\infty
\end{equation}
uniformly. In dimension three there are $C<\infty$ and $\varepsilon>0$
depending only on $M$ such that
\begin{equation}\label{B:eq:polygap}
 N_D(k)\le c_3 |D|k^3-\varepsilon\frac{|D|k^3}{1+k r(D)}
 \qquad\text{if }\quad |D|k^3\ge C
 \quad\text{or}\quad \operatorname{diam}(D)/r(D)\ge C .
\end{equation}
In particular strict Dirichlet P\'olya holds above a common eigenvalue
index for all such three-dimensional polytopes, including all tetrahedra.
\end{theorem}

The issue in \eqref{B:eq:polyweyl} is uniformity in the shape.
In \eqref{B:eq:polygap} the first alternative allows a bounded value of
$k r(D)$ and the second allows every positive frequency. Neither
constant is effective.

\paragraph{Relation to earlier work.}
Blanchi \cite{Bl} proves an anisotropic P\'olya inequality in the plane for piecewise $C^1$ Lipschitz domains, with an optimal directional constant in a different normalization. For each fixed connected domain in our planar class his Theorem~1 already implies \eqref{B:eq:main}, since the maximal transverse interval length is bounded by the diameter before stretching. Our planar assertion allows disconnected sets and is uniform on compact smooth families. We follow his separation of the frequency regimes and his use of transverse profiles and bracketing. His Theorem~2 gives a two-sided approximation for $k=o(t)$, where $t$ is the planar stretch, and an upper bound without this restriction. At high frequency he cuts the planar domain and uses boundary transport. We use local wave traces instead, which work in every dimension. For smooth domains our two-term formula at high frequency is two-sided for every relative rate. Frank and Larson \cite[Theorem~1.8]{FL} identify such partially semiclassical limits for collapsing convex sets. Their study of sharp Riesz inequalities on convex domains also explains why a change of order by one half occurs in dimension reduction. Their Theorem~5.2 gives the leading term for arbitrary convex sets when $k r(D)$ diverges, with a logarithm in the error bound. In \eqref{B:eq:polyweyl} we identify the second term uniformly for a bounded number of facets. We give both bounded-frequency brackets directly, including for nonconvex limit sets with regular sections almost everywhere. For thin Cartesian products see also He and Wang \cite{HW}. For the three-dimensional application we use the planar result of Tang and Wang \cite{TW}. Filonov, Levitin, Polterovich and Sher \cite{FLPS} prove the strict ball inequality in every dimension $d\ge2$.

Our high-frequency argument uses Ivrii's local boundary estimates and propagation theory \cite{Iv}. See also Peng and Wu \cite{PW} for quantitative two-term estimates on smooth domains. We need estimates stable under stretching even when global boundary charts degenerate. We localize at a variable scale, control the exceptional patches in the original coordinates, and use finite propagation times on the remaining patches. We do not need a bound on the rate of approach to the joint limit.

\section{Local spectral traces on varying domains}\label{B:sec:high-local}

We prove the high-frequency estimates by localization in physical space.
A long direction survives as a translation symmetry of almost every
limiting local domain. This will exclude returns in phase space.
Near exceptional fibers we use a shorter length scale and a local
remainder bound.

For a bounded smooth open set $D$ let $P_D=\sqrt{-\Delta_D}$ with
Dirichlet boundary condition. For a real smooth cutoff $\psi$ define
\begin{align}
 \mathcal R_D(k,\psi)
  &=\operatorname{Tr}\big(\psi\,\mathbf 1_{[0,k]}(P_D)\,\psi\big)
     -c_d k^d\int_D\psi^2\,dx
     +\tfrac14 c_{d-1}k^{d-1}\int_{\partial D}\psi^2\,dS .
 \label{B:eq:local-discrepancy}
\end{align}
Both integrals refer to the actual domain at the frequency in question.
We use the following local version of the billiard argument. We detail
the uniformity because the diameters need not be bounded.

\subsection{The short-time input}

In an interior patch or a smooth boundary chart, with $\psi$ supported
in a smaller patch, we use
\begin{equation}\label{B:eq:patch-basic}
 |\mathcal R_D(k,\psi)|\le
 C k^{d-1}\int_D\psi^2\,dx+C_\psi k^{d-2},\qquad k\ge1 .
\end{equation}
Here the chart radii, metric ellipticity bounds and smooth seminorm
bounds for the charts are fixed. Only the second constant also requires
bounds for derivatives of the cutoff. We take cutoffs bounded by one.

This is the integrated local estimate of Ivrii
\cite[Theorem~7.3.11(i),(iii), (7.3.34), pp.~679--681]{Iv} with
semiclassical parameter $k^{-1}$ and upper energy one.
The lower endpoint is below the spectrum. To identify the leading
error factor in (7.3.9), use the two multipliers in (7.3.7), both
equal to $\psi$, with a fixed auxiliary partition in tangential
momentum. One may take a partition with sum of squared moduli one,
inserted between the two spatial cutoffs in the cyclic trace.
The principal symbols include these spatial factors
\cite[p.~664 and Theorem~7.2.17(ii),(vi)]{Iv}. The short time is
fixed by the phase patches before insertion of the spatial cutoffs.
The energy-surface density of the localized square, as in
\cite[(4.4.24)--(4.4.29), (4.4.35)--(4.4.37) and Theorem~4.4.12]{Iv},
is in Euclidean coordinates
\[
 (2\pi)^{-d}\int_D\int_{\R^d}\psi(x)^2\delta(1-|\xi|^2)\dd\xi\dd x
 =\tfrac d2 c_d\int_D\psi^2\dd x .
\]
In particular the contribution to the error of a strip of thickness
$\varepsilon$ in a fixed chart is
$O(\varepsilon k^{d-1})+O_\varepsilon(k^{d-2})$,
as explained in \cite[p.~681]{Iv}. This estimate is for the error
\emph{after} including the boundary term. The interior subprincipal
term is zero. The Dirichlet boundary coefficient is the negative
reflected term in the flat half-space model. Integrating that term
in the positive normal coordinate gives $-1/4$ times the tangential
phase volume, as in \eqref{B:eq:local-discrepancy}.

We recall the local hypotheses used here, in particular
\cite[(7.1.37)--(7.1.38) and Theorem~7.3.10(ii)]{Iv}. In a flattened boundary
chart, after conjugating the volume density, the principal form is
positive elliptic with fixed bounds, the boundary operator is the
Dirichlet trace and the frozen half-line problem is semibounded.
In the elliptic zone the decaying normal mode has nonzero trace,
giving the complementing estimate by scaling. At unit energy the
interior momentum derivative does not vanish. Near glancing one uses
the tangential momentum direction parallel to the tangential covector.
Near normal incidence the two separated real normal roots allow
opposite normal momentum directions in the integrated trace theorem.
These are open conditions with uniform margins on a finite cover of
the relevant compact phase charts. See also the verification for
the short-time trace in \cite[proof of Proposition~12.1, pp.~28--29]{PW}.
Only the scalar Dirichlet case is needed. The constants in
\eqref{B:eq:patch-basic} use local chart bounds, with a common small
time before the cutoff derivatives enter. Coarse estimates on any
fixed window are uniform as well. Indeed the Dirichlet heat kernel
is dominated by the free heat kernel, so for any bounded measurable $V$
\begin{equation}\label{B:eq:local-heat}
 \operatorname{Tr}\big(\mathbf1_V\mathbf1_{[0,s]}(P_D)\mathbf1_V\big)
 \le C_d |V\cap D| s^d \qquad (s>0).
\end{equation}

\subsection{The local limits}

\begin{lemma}\label{B:lem:stretch-local}
Suppose $D_j$ are bounded smooth open sets which converge smoothly
on every bounded window to either a bounded open ellipsoid or
$G\times\R^p$, where $p\ge1$ and $G$ is a nonempty bounded smooth
open set in $\R^{d-p}$, $1\le d-p<d$. Here smooth local convergence
means smooth convergence of the boundary graphs with the same
interior side and no additional walls on compact subsets.
Let $\psi_j$ be real smooth cutoffs supported in a common compact
window with all smooth seminorms bounded. If $k_j\to\infty$, then
\[
 \mathcal R_{D_j}(k_j,\psi_j)=o(k_j^{d-1}).
\]
\end{lemma}

\begin{proof}
We first verify two facts about the limiting billiards. Almost every
initial interior unit covector has a regular trajectory with finitely
many transverse reflections on each bounded time interval, and almost
none return to their initial position \emph{and} covector at a nonzero
time.

For a bounded smooth table, regularity almost everywhere follows
from \cite[Theorem~7.4.8, pp.~685--686]{Iv}. To recall the measure
argument, tangent flights form a null set by parametrizing the
tangent wall point, tangent direction and flight time. Regular
collisions preserve the flux $|\omega\cdot n|\,dS\,d\omega$ by the
straight-flight Jacobian and reflection, so a first tangency after
any finite number of regular contacts is also exceptional.
The integral of the number of regular impacts up to time $T$ is
bounded by $T$ times the total incoming flux. Indeed the map to the
incoming wall state and impact time has that flux Jacobian for each
successive impact, and the images for different impact numbers are
disjoint by backward uniqueness along the finite regular itinerary.
Monotone convergence excludes accumulation almost everywhere.
For a bounded smooth open subset of the line the assertion follows
directly on its finitely many intervals. On a cylinder, apply this
argument to $G$ with time rescaled by the length of the transverse
velocity, and use polar coordinates and Fubini. Purely axial rays are
regular. The axial velocity is constant, so a return requires that
it vanish, a null condition.

For a bounded ellipsoid the collision map is real analytic on the
connected manifold of post-impact inward unit vectors. The next
intersection is given by the second root of a quadratic. No positive
iterate is the identity. To see this, fix the number of flights and
let the initial direction at a wall point tend to a tangent. The
absolute derivative along the ray of the defining quadratic agrees
at the two ends of a flight and is preserved at a reflection. Hence
all those flight lengths tend to zero by positive definiteness,
and so do the velocity changes since the defining gradient is
bounded below on the wall. Each displacement then has a positive
component along the limiting tangent. Each iterate's fixed set is
therefore null by real analyticity. Take a countable union and use
flight-time coordinates to obtain the assertion in the interior.
Compare \cite[Theorem~7.4.17 and Remark~7.4.18]{Iv}.

\smallskip
\noindent\emph{Separating the boundary.}
Use smooth cutoffs whose squares sum to one to separate a strip of thickness
$O(\varepsilon)$ and a region at distance at least $c\varepsilon$
from the wall in the given window. Limiting charts suffice for all
large $j$. The strip costs
$O(\varepsilon k_j^{d-1})+O_\varepsilon(k_j^{d-2})$
by \eqref{B:eq:patch-basic}. At fixed $\varepsilon$ it remains to compare
an interior weighted trace to the free one. Write $k=k_j$, $h=1/k$,
$D=D_j$ and $\psi$ for an interior cutoff. Choose $t_0>0$ smaller
than the distance to the wall on a slightly enlarged support, uniformly
for large $j$.

\smallskip
\noindent\emph{Good initial data at fixed time.}
We use the two propagation times of \cite[(4.5.8)--(4.5.17), pp.~354--356]{Iv}.
Fix $T>1+t_0$, then $\alpha>0$. On the limiting unit phase surface
over the compact interior patch choose a compact set of regular initial
data with complement of measure less than $\alpha$ and with no returns
for $t_0/2\le |t|\le T+1$. The preceding full-measure assertions
and inner regularity allow this choice. One can also discard the
null set with an impact at either final time, by flight-time coordinates.
Each retained trajectory has finitely many transverse hits and
positive clearance from the wall off small neighborhoods of the hits.
Thus tangential near misses elsewhere on a flight are controlled as
well. On a finite cover of the compact set we have uniformly regular
itineraries and positive separation from a phase return over the stated
times. Near a hit the starting point is separated from the wall,
and away from the hits the separation follows by continuity.
By the implicit function theorem at the transverse contacts and
smooth convergence on the window enlarged by $T+2$, the same
properties hold on a fixed open neighborhood for all large $j$,
up to time $T$. The unit-speed flow is homogeneous in the covector,
so one may include a thin frequency annulus.

Choose a smooth real $\theta(x,\xi)$ supported in this neighborhood
and equal to $\pi/2$ on the compact set. Use two semiclassical Weyl
operators $Q_i$ with symbols
\[
 q_1=\psi(x)\sin\theta(x,\xi),\qquad
 q_0=\psi(x)\cos\theta(x,\xi).
\]
Localize their kernels on both sides within the enlarged interior
patch by cutoffs equal to one near the spatial support. The operator
$Q_0$ is multiplication by $\psi$ plus a compact-frequency term.
The first-order term in the Weyl product of a real symbol with itself
vanishes. Consequently
\[
 Q_1^*Q_1+Q_0^*Q_0=\psi^2+O_{L^2\to L^2}(h^2)
\]
with the remainder localized on both sides in the fixed patch.
Its contribution through frequency $k$ is $O(k^{d-2})$ by
\eqref{B:eq:local-heat}, also in free space.

\smallskip
\noindent\emph{Propagation with reflections.}
For each $i$ form a positive symmetric measure $\mu_i$ by weighting
the spectral measure of $P_D$ by $Q_i^*Q_i$ under the trace, and
putting half the mass at each frequency sign. Write $\mu_i^0$ for
the free analogue. Their Fourier transforms are localized cosine
traces, understood in the distributional sense for $i=0$. Their masses on $[-s,s]$ are $O((1+s)^d)$ by
\eqref{B:eq:local-heat} and boundedness of the operators.
For $|t|\le t_0$ the actual and free traces coincide by finite
propagation. For the good part $Q_1$ we also have
\begin{equation}\label{B:eq:stretch-wave}
 \int e^{it\tau/h}\chi(t)
 \operatorname{Tr}\big(Q_1\cos(tP_D)Q_1^*\big)\,dt=O_N(h^N)
\end{equation}
for every $N$, uniformly near $\tau=1$ and $\tau=-1$, whenever
$\chi$ is smooth and supported in $t_0/2\le|t|\le T$.
The same holds in free space.

We detail the local construction behind \eqref{B:eq:stretch-wave}. Compare
the hyperbolic zone discussion after \cite[(3.2.40)--(3.2.41), p.~235]{Iv},
the trace restriction \cite[(4.5.19), p.~356]{Iv} and
\cite[Remark~4.5.1(i), p.~360]{Iv}. The interior hypothesis (4.5.28)
there would exclude impacts. We use only transverse reflections and
give the corresponding finite-time argument here.

Partition the input operator $Q_1^*$ into the finite itinerary patches
above, localizing further in time if necessary. At time zero, in
interior coordinates write the initial kernel in right quantization,
with phase $(x-y)\cdot\eta$ and amplitude depending on $(y,\eta)$,
modulo smooth errors of arbitrary order. Here $\eta$ stays in a compact
annulus away from zero. Apply the two free half-wave propagators to
this input with equal weights. Their phases are
$(x-y)\cdot\eta\pm t|\eta|$ and their initial velocities cancel. At a wall write the wave
symbol in boundary normal coordinates as
$\sigma^2-\xi_n^2-|\xi_{\rm tan}|^2_{x_n}$, where $\sigma$ is dual
to time. At either sign of the temporal frequency, the derivative
in $\sigma$ is bounded away from zero. On the retained impacts the
two normal roots are real, distinct and uniformly separated.

Subdivide the propagation into short pieces with intermediate
interior time slices, including slices just before and after each
reflection. For a reflection piece, start with a localized free wave.
Prescribe its phase restricted to the wall as the boundary value of
the reflected eikonal, choosing the other normal root. The wall is
noncharacteristic for this eikonal Cauchy problem because the normal
velocity does not vanish. The characteristic construction therefore
gives a smooth phase in a short outgoing strip. Inserting
$e^{i\Phi/h}\sum_{j=0}^M h^j a_j$ into the wave equation gives the
eikonal equation and then the transport equations along these rays.
In Euclidean coordinates the transport operator is
$2\Phi_t\partial_t-2\nabla\Phi\cdot\nabla+\Box\Phi$,
where $\Box=\partial_t^2-\Delta$. At each order take the outgoing
boundary amplitude to be the negative of the incoming one. This
matches the Dirichlet trace and preserves the temporal sign.
The incoming and outgoing waves thus give the solution through the
hit. On the interior of a flight the two signs propagate separately
by the free wave equation. Indeed the opposite first-order factor of
the wave operator is elliptic on each sign branch, so the Cauchy
data there satisfy the corresponding half-wave equation to the
order of the construction. Apply this factorization in an open
interior time slab about the restart, at spatial momenta bounded
away from zero, before restricting to the intermediate time slice.
The new branch then matches both displacement and velocity to
arbitrary order. A smooth time cutoff in an overlapping interior
slab glues the two descriptions with an error of the same kind.

Compose the local propagators at the intermediate slices, retaining
the integration variables of the compositions. In this way no absence
of caustics over the whole itinerary is needed. Each short piece can
be taken with a slightly larger phase patch than the propagated
support. Cutoffs may be set equal to one there, since on the supports
of their derivatives the incident packet is negligible by integration
by parts in its phase variables. Equivalently one can insert interior
phase cutoffs equal to one on the transported support at each restart.
All these constructions are on finitely many patches at fixed
$T,\alpha,\varepsilon$. The root separation, smooth chart bounds and
clearance off the impact neighborhoods are uniform. Thus the
characteristic and transport equations have uniform bounds on smaller
patches. Solving to sufficiently many orders gives defects of
arbitrarily high order in $h$ in the wave equation, initial data and
boundary values, in every fixed finite set of seminorms. The powers
lost by differentiating the phases and by the finite integrations
are fixed for any prescribed seminorm.

To control the error in the exact wave, lift the residual Dirichlet
trace in the local collars using a fixed smooth cutoff in the normal
variable. This costs at most two extra derivatives in the wave
equation. After lifting, Duhamel's formula and
$\|\sin(tP_D)/P_D\|_{2\to2}\le |t|$ bound the remaining error for
$\cos(tP_D)Q_1^*$ in $L^2$ of the two spatial variables by $O(h^N)$
for any prescribed $N$, by choosing the construction order large
enough. All defects are supported in a fixed enlarged window, so
no global volume or spectral gap enters this bound. Taking the trace
after composition with $Q_1$ costs at most its Hilbert--Schmidt norm
$O(h^{-d/2})$.

Finally, stationarity in the intermediate variables would match the
successive positions and covectors, with specular reflection at each
hit. For initial and final covectors $\eta,\xi$ of the ray,
the spatial kernel covector in $(x,y)$ is $(\xi,-\eta)$. Restricting to
the spatial diagonal and integrating would require both equal endpoints
and $\xi=\eta$. This is excluded uniformly on the chosen compact
patches. Nonstationary phase, for either temporal sign, proves
\eqref{B:eq:stretch-wave}. The argument with no wall gives the free
assertion.

\smallskip
\noindent\emph{Passing to the sharp count.}
Take a nonnegative even Schwartz function $\rho$ of mass one,
positive near zero, with Fourier support in $(-1,1)$, and put
$\rho_b(s)=b\rho(bs)$. Use $b=T$ for $i=1$ and $b=t_0$ for $i=0$.
In a small fixed relative neighborhood of each edge of $[-k,k]$,
the convolutions $\rho_b*\mu_i$ and $\rho_b*\mu_i^0$ agree up to
$O_N(k^{-N})$. The same applies to their integrals over $[-k,k]$.
Indeed, for this last assertion the Fourier factor is
$2\sin(kt)/t$ times the smooth time cutoff. The trace difference
is zero for small times and \eqref{B:eq:stretch-wave} applies to
the remaining two oscillatory terms. This avoids any integration
of a high-frequency estimate down to zero frequency.

For $s>0$ the free density is
\[
 \frac{s^{d-1}}{2(2\pi)^d}\int_{\mathbb S^{d-1}}
       \|Q_i e^{isx\cdot\omega}\|_2^2\,d\omega .
\]
Near $s=k$ the squared norm is
$\int |q_i(x,hs\omega)|^2\,dx+O(h)$ by application of the symbol
to the plane wave. The principal integral in position and angle
is bounded by $C M_i$, where $M_1=1$ and $M_0=\alpha$, by the
choice of the compact set and continuity after shrinking the
relative frequency neighborhood. The constant $C$ is independent
of $T,\alpha$. The same leading bound applies after convolution
at fixed $b$ by rapid decay. The lower bound on $\rho_b$ near zero
and positivity of the measures now bound the mass of every
interval of length $c/b$ near an edge by
$C b^{-1} k^{d-1}(M_i+o(1))$, for both measures.
Summing these bounds against the rapidly decreasing tails of the
smoothed step gives the same bound for the difference between
sharp and smoothed counts, including endpoint atoms. Outside the
relative neighborhoods the polynomial mass bound makes the
error rapidly decreasing.

The interior discrepancy divided by $k^{d-1}$ therefore has
limsup in absolute value at most $C(T^{-1}+\alpha/t_0)$.
At fixed $\varepsilon$ choose $T$ large and then $\alpha$ small
before taking $k\to\infty$. This proves the interior assertion.
Finally let $\varepsilon$ decrease to zero in the strip estimate.
\end{proof}

\section{Summing the local estimates under stretching}\label{B:sec:high-sum}

\begin{proof}[Proof of Theorems~\ref{B:th:joint} and~\ref{B:th:ellweyl}]
By the sequential criterion, take $k_j\to\infty$ and write
$D_j=A_j\Omega_j$, with shortest singular value $s_1=1$.
For Theorem~\ref{B:th:joint} assume $s_d\to\infty$ and smooth
convergence of the unstretched sets. For Theorem~\ref{B:th:ellweyl}
take $\Omega_j$ to be the unit ball, with no condition on $s_d$.

By singular value decomposition, discard an output rotation and
pass to a subsequence along which each singular value has a limit
in $[1,\infty]$ and the input rotations converge. Absorb those
rotations and the $m\ge1$ bounded singular values into a smoothly
convergent sequence $U_j\to U$. We have
\[
 D_j=B_j U_j,\qquad B_j=I_m\oplus L_j,\qquad p=d-m ,
\]
where the $p$ diagonal entries of $L_j$ tend to infinity.
The case $p=0$ occurs only in the ellipsoid assertion and then
$U$ is an ellipsoid. We take $\det L_j=1$ in that case.
All unstretched $U_j$ lie in a fixed ball and $|D_j|$ is comparable
to $\det L_j$.

\subsection*{An integrable local scale}
Choose smooth defining functions $f_j$ positive inside $U_j$
and converging smoothly to a defining function $f$ of $U$.
They may be obtained from signed distance on a common tubular
neighborhood, flattened to positive and negative constants on
the two sides off that collar. Thus $|\nabla f_j|$ is bounded
below in a fixed boundary collar. On $\overline D_j$ put
\[
 F_j(X)=f_j(B_j^{-1}X),\qquad
 g_j(X)=\big(F_j(X)+|\nabla F_j(X)|^2\big)^{1/2}.
\]
The scale $g_j$ is positive and bounded above uniformly.
The second derivatives of the ambient $F_j$ are uniformly bounded.
If $X,Y\in\overline D_j$ and $|Y-X|\le c g_j(X)$, Taylor's
inequality gives
\[
 |F_j(Y)-F_j(X)|\le(c+C c^2)g_j(X)^2,\qquad
 |\nabla F_j(Y)-\nabla F_j(X)|\le C c g_j(X).
\]
Consequently these scales are comparable, with ratio tending
uniformly to one as $c\downarrow0$. No segment inside the domain
is needed for this use of Taylor's inequality.
Writing $g=g_j(X)$, the defining function
$g^{-2}F_j(X+gz)$ has bounded derivatives of every fixed order
on a small fixed ball about zero. Its value plus its squared
gradient norm at zero is one. If the wall is near zero the
gradient thus stays bounded away from zero on that ball.
The resulting scaled charts have uniform smooth graph bounds
and a uniform lower volume fraction for the part inside the domain.

Suppress $j$ in the covering notation. Choose a maximal disjoint
family of balls with centers $X_i\in\overline D_j$ and radii
$c g_i$, $g_i=g_j(X_i)$, with $c$ fixed sufficiently small.
For each $j$ the family is finite by compactness and positivity
of the scale. Fourfold dilates cover and fivefold dilates have
bounded overlap by scale comparability at intersecting dilates.
Take a squared partition of unity $\sum_i\psi_i^2=1$ on
$\overline D_j$ supported on the fivefold dilates.
Indeed start with smooth bumps equal to one on the fourfold
dilates, then divide by the square root of the sum of squares,
regularizing the denominator smoothly away from the covered set.
The rescaled cutoff seminorms are bounded uniformly.

By \eqref{B:eq:patch-basic} at frequency $k_j g_i$ in the scaled chart,
\begin{equation}\label{B:eq:rough-chart}
 |\mathcal R_{D_j}(k_j,\psi_i)|\le C(k_j g_i)^{d-1}.
\end{equation}
If $k_j g_i$ is bounded, use \eqref{B:eq:local-heat} and the graph
area bound directly. For small scales, disjointness, the volume
fraction bound and change of variables give
\begin{equation}\label{B:eq:small-scales}
 \frac1{\det L_j}\sum_{g_i<\delta}g_i^{d-1}
 \le C\int_{\{0<f_j<C'\delta^2\}}\frac{dx\,dy}{\sqrt{f_j(x,y)}}
 \le C''\delta .
\end{equation}
Indeed, the integral of $1/g_j$ over the part inside $D_j$ of
each disjoint ball dominates a constant times $g_i^{d-1}$.
There $g_j\ge\sqrt{F_j}$, and on the indicated balls
$F_j\le C'\delta^2$. The last inequality follows by coarea
in the common collar of the unstretched sets.

\subsection*{Critical values and local cylinders}
Suppose $p>0$ and use coordinates $(x,y)\in\R^m\times\R^p$.
The critical values $\mathcal Z$ of the projection
$(x,y)\mapsto y$ on $\partial U$ form a compact null set by Sard's
theorem. They are the images of the wall points with $\nabla_x f=0$.
For fixed $\delta$ discard also the centers with $g_i\ge\delta$
whose preimages $B_j^{-1}X_i$ have $y$-coordinate within $\tau$
of $\mathcal Z$. For all sufficiently large $j$ their sum satisfies
\begin{equation}\label{B:eq:critical-cost}
 \frac1{\det L_j}\sum_{\text{discarded},\ g_i\ge\delta}g_i^{d-1}
 \le C\delta^{-1}
       |\{y:\operatorname{dist}(y,\mathcal Z)<2\tau\}|.
\end{equation}
In fact their disjoint balls have uniform interior volume fraction,
the preimages have $y$-diameter tending uniformly to zero, and the
$x$-sections of $U_j$ have bounded volume. For $p=0$ there is no
such exclusion.

For the remaining centers the discrepancy is $o(k_j^{d-1})$
uniformly at fixed $\delta,\tau$. Otherwise take a violating
sequence of centers $X^{(j)}$. Pass to a subsequence with
$B_j^{-1}X^{(j)}\to(x_0,y_0)$ in $\overline U$.
When $p>0$, translation by these centers gives, on every fixed
window, smooth convergence
\[
 F_j(X^{(j)}+(u,v))\longrightarrow f(x_0+u,y_0).
\]
The value $y_0$ is regular, so every limiting zero is a regular
wall, and the limiting domain is
$(U_{y_0}-x_0)\times\R^p$, where
$U_y=\{x:(x,y)\in U\}$. This section is nonempty even if the
limiting center lies on the wall, since there is an inward
displacement in $x$. If $p=0$ the translated limit is a bounded
ellipsoid. In both cases the translated cutoffs have uniformly
bounded support and smooth seminorms at fixed $\delta$.
Lemma~\ref{B:lem:stretch-local} contradicts the violation.

The number of retained centers is $O_\delta(\det L_j)$.
Sum \eqref{B:eq:local-discrepancy} using the squared partition,
including its restriction to the boundary. After division by
$|D_j| k_j^{d-1}$, the retained terms tend to zero. For the
remaining terms use \eqref{B:eq:rough-chart}--\eqref{B:eq:critical-cost},
first letting $\tau\downarrow0$ at fixed $\delta$ and then
$\delta\downarrow0$. This proves both assertions.
\end{proof}

\section{The count at bounded frequency}\label{B:sec:bracket}

Use orthogonal changes of variables and the singular value decomposition. For any sequence of sets in a fixed compact smooth family and maps with $s_1=1$ and $s_d\to\infty$, we may pass to a subsequence with $m$ singular values converging to finite limits and the remaining $p=d-m\ge1$ singular values tending to infinity. Absorbing the right orthogonal factors into the original family, the images have the form
\[
 (I_m\oplus L_j) V_j,\qquad V_j=(B_j\oplus I_p)\Omega_j\longrightarrow
 V=(B\oplus I_p)\Omega .
\]
Here $B_j\to B$ are positive diagonal $m$-dimensional matrices with first entry one and ordered entries. All diagonal entries of $L_j$ diverge. We have passed to smooth convergence of the rotated sets $\Omega_j$ to $\Omega$. For $y\in\R^p$ write $V_y=\{x\in\R^m:(x,y)\in V\}$.

We use the inner Dirichlet and outer mixed brackets of
\cite[Sections~2--3]{Bl} and \cite[Section~7]{FL}. For this prescribed
splitting we give the details at regular fibers, allowing nonconvex
sets and arbitrary relative rates in the long coordinates.

\begin{lemma}\label{B:lem:bounded}
If $k_j\to k\in(0,\infty)$ then
\begin{equation}\label{B:eq:bracket}
 \lim_{j\to\infty}\frac{N_{(I_m\oplus L_j)V_j}(k_j)}{\det L_j}
 = c_p \int_{\R^p} \sum_\ell \big(k^2-\lambda_\ell(V_y)\big)_+^{p/2}\dd y .
\end{equation}
The sum on empty sections is zero. Values on critical sections can be ignored.
\end{lemma}
\begin{proof}
Partition a fixed box strictly containing all the projections onto the long coordinates into cubes $Q$ of side $h$. For each cube use the outer and inner transverse sets
\begin{align*}
 U_{Q,h}&=\{x:\dist(\{x\}\times\overline Q,\overline V)<h\},\\
 W_{Q,h}&=\{x:\dist(\{x\}\times\overline Q,\R^d\setminus V)>h\}.
\end{align*}
For fixed $h$ and large $j$, the section of $V_j$ at every $y\in Q$ contains $W_{Q,h}$ and is contained in $U_{Q,h}$. This follows from smooth convergence, which gives both outer containment and eventual inclusion of compact subsets of $V$.

For the upper bound use the Dirichlet problem on $U_{Q,h}$ and the Neumann problem on $L_jQ$ in the product. Indeed, restriction of zero-extended smooth compactly supported tests to the long boxes defines an isometry for the mass and gradient integrals summed over the pieces. For each piece the transverse functions have zero Dirichlet data on the larger transverse set. Passing to the form closure gives the upper count by min--max. For the lower bound use all Dirichlet conditions on the disjoint inner product domains $W_{Q,h}\times L_j Q^\circ$. Neither argument requires regularity of the auxiliary transverse sets.

On each fixed transverse set take the sum over its eigenvalues and count the longitudinal modes. The frequencies in the long box are $\pi n_i/(h L_{j,ii})$, with the $n_i$ nonnegative for Neumann and positive for Dirichlet. Dividing by $\det L_j$, either count at squared energy tending to $u$ converges to $c_p|Q|u_+^{p/2}$ by Riemann sums on the orthant. For $u=0$ use comparison with every positive radius. A common enclosing transverse ball bounds the number of contributing indices uniformly. Thus the two bounds are integrals of step functions with the right-hand expression of \eqref{B:eq:bracket} evaluated on the corresponding transverse sets.

Take a sequence of meshes tending to zero. Outside the union of cube boundaries and the critical values of the projection of $\partial V$ to $\R^p$, each $V_y$ is smooth or empty and its closure is the section of $\overline V$. The exceptional set is null by Sard's theorem. The closure statement follows by transversality at every boundary point in that plane. For fixed such $y$, all compact subsets of $V_y$ eventually lie inside $W_{Q(y),h}$, while $U_{Q(y),h}$ contains $V_y$ and eventually lies inside any prescribed neighborhood of its closure, by sequential compactness. If $V_y$ is empty the outer sets are eventually empty.

For nonempty sections the inner eigenvalues converge by compactly supported approximation and min--max. For the outer ones, take the first finitely many orthonormal eigenfunctions extended by zero in a common bounding ball. Their energies are bounded by inclusion. Subsequential limits are strong in $L^2$ and weak in $H^1$, supported in $\overline{V_y}$, and thus in $H^1_0(V_y)$ by smoothness. Applying lower semicontinuity to linear combinations gives the reverse spectral bound by min--max. Hence both step functions converge almost everywhere to the desired integrand. They have a common bound and bounded support, proving \eqref{B:eq:bracket}.
\end{proof}

\section{An exact limiting remainder}\label{B:sec:profile}

Blanchi \cite[Section~6, (20)]{Bl} takes the infimum of a directional
profile for the sharp planar coefficient. Here the normalization
includes every $k>0$, and the infimum also ranges over the number
of long directions and all finite stretches in the others.

Take a compact family $\mathcal C$ as in Theorem~\ref{B:th:joint}, enlarged by all orthogonal images. Fix an integer $1\le p_0\le d-1$. For integers $p_0\le p<d$ take all sets $V=(B\oplus I_p)\Omega$ with $\Omega\in\mathcal C$ and $B$ as above, allowing arbitrarily large finite entries. Define
\[
 \mathcal D_p(V,k)=(1+k)\left(c_d-\frac{c_p}{|V|k^d}
     \int_{\R^p}\sum_\ell(k^2-\lambda_\ell(V_y))_+^{p/2}\dd y\right).
\]
\begin{proposition}\label{B:prop:profile}
With the singular values still normalized by $s_1=1$, we have
\begin{equation}\label{B:eq:profile}
 \lim_{L\to\infty}\ 
 \inf_{\substack{\Omega\in\mathcal C,\ A:\ s_1=1\\s_{d-p_0+1}\ge L,\ k>0}}
 (1+k)\left(c_d-\frac{N_{A\Omega}(k)}{|A\Omega|k^d}\right)
 =\inf_{\substack{p,V\ \mathrm{as\ above}\\k>0}}\mathcal D_p(V,k).
\end{equation}
The infimum on the right uses the choices just described. Its value is strictly positive if every individual profile at finite positive frequency is strictly positive.
\end{proposition}
\begin{proof}
Every profile on the right is obtained as a limit on the left by taking $L_j=j I_p$ at fixed $V,k$ in Lemma~\ref{B:lem:bounded}. For the reverse bound, consider any sequence with $s_{d-p_0+1}\to\infty$. Pass to the decomposition of Section~\ref{B:sec:bracket}, so $p\ge p_0$, and to a limit for $k_j$ in $[0,\infty]$. If the limit is positive and finite, the limiting deficit is $\mathcal D_p(V,k)$ by the lemma. At zero it is $c_d$ since all sets are contained in a slab of bounded width along the shortest direction, so the first eigenfrequency is bounded away from zero. This value occurs also in the limit of each fixed profile at zero.

At infinity, Theorem~\ref{B:th:joint} and the surface change of variables give the limiting deficit
\begin{equation}\label{B:eq:edge}
 \frac{c_{d-1}}{4|\Omega|}\int_{\partial\Omega}
          |(B^{-1}\oplus 0)\mathbf n(x)|\dd S(x)
\end{equation}
with $\mathbf n$ the exterior unit normal. It is uniformly positive, since the integrand dominates $|n_1|$ and the integral of $x_1 n_1$ is $|\Omega|$ by the divergence theorem. The original family lies in a fixed ball.

For the same $V$, \eqref{B:eq:edge} is the limit of $\mathcal D_p(V,k)$ as $k\to\infty$. Indeed for any such sequence of frequencies $k_j$, apply Lemma~\ref{B:lem:bounded} separately at each fixed $k_j$ to choose a scalar long stretch at least $j$ making the normalized deficit differ from $\mathcal D_p(V,k_j)$ by less than $1/j$. Now apply Theorem~\ref{B:th:joint} to this diagonal sequence. Thus in every case the limit is at least the right infimum.

This subsequence argument excludes a left limit of $-\infty$ by taking a sequence of deficits tending to $-\infty$ with stretch tending to infinity. Applying it to a minimizing sequence gives equality and proves the strictness assertion, since in that case all three types of subsequential limit are positive.
\end{proof}

\section{Strict profile inequalities}

\begin{proof}[Proof of Theorem~\ref{B:th:main}]
We check the strict profile criterion of Proposition~\ref{B:prop:profile}. The distinction between one and several long directions follows the dimensional comparison in \cite[Section~5, in particular (5.3)]{FL}. For $p\ge2$ take a nonempty regular section $U=V_y$, and put $f(t)=(k^2-t)_+^{p/2}$. This is convex. For each normalized Dirichlet eigenfunction, extended by zero, the eigenvalue is the expectation of $|\xi|^2$ under the probability measure $|\widehat u(\xi)|^2\dd\xi$, with the unitary Fourier convention. Jensen's inequality and Bessel's inequality applied to plane waves yield
\begin{equation}\label{B:eq:section}
 c_p\sum_\ell f(\lambda_\ell(U))
 <\frac{c_p|U|}{(2\pi)^m}\int_{\R^m}f(|\xi|^2)\dd\xi
 =c_d |U|k^d .
\end{equation}
For strictness sum only over the finite set of eigenvalues below $k^2$. Equality would put almost every plane wave of frequency in the open $k$-ball in the span of this finite set. Distinct plane waves on a nonempty open set are linearly independent by restriction to a short segment in a generic direction. The last equality integrates the $p$-dimensional sections of the frequency ball. Integration in $y$ proves strictness of the profile. This applies to item~(1) with $p_0=2$.

For $p=1$ it suffices that $N_U(r)\le c_m|U|r^m$ for every $r>0$ on almost every nonempty section. Integrate against $r/\sqrt{k^2-r^2}$ on $(0,k)$. Each eigenvalue then contributes $(k^2-\lambda_\ell)^{1/2}_+$ and the interval below the first eigenfrequency gives strictness. This proves \eqref{B:eq:section} also in this case. In item~(2) the plane sections are convex and the estimate follows from Tang and Wang \cite[Theorem~1.2]{TW}. In item~(3) the sections are unions of intervals, for which the count follows from the elementary interval spectrum and addition. Thus $p_0=1$ works in both cases.

For item~(4) the remaining case $p=1$ has sections $\sqrt{1-y^2}\,K$ for $|y|<1$, where $K$ is an $m$-dimensional ellipsoid. We do not need a spectral inequality for $K$. Instead set
\[
 F(t)=\int_{-1}^{1}\left(k^2-\frac{t}{1-y^2}\right)_+^{1/2}\dd y ,
 \qquad x=(1-t/k^2)_+\quad(t\ge0).
\]
On substituting $y=\sqrt{x}\,u$ we obtain
\[
 F(t)= k x\int_{-1}^{1}
                 \left(\frac{1-u^2}{1-xu^2}\right)^{1/2}\dd u .
\]
Expanding $(1-xu^2)^{-1/2}$ gives a sum of nonnegative multiples of $x^{j+1}$, $j\ge0$, with monotone convergence also at $x=1$. Thus $F$ is convex in $t$. Apply the plane-wave argument of \eqref{B:eq:section} to $F$ and the eigenfunctions of $K$. We obtain
\[
 c_1\sum_\ell F(\lambda_\ell(K))
 <\frac{c_1|K|}{(2\pi)^m}\int_{\R^m}F(|\xi|^2)\dd\xi
 = c_d k^d |K|\int_{-1}^1(1-y^2)^{m/2}\dd y .
\]
The last integral times $|K|$ is $|V|$, so this profile too is strictly positive. In all cases Proposition~\ref{B:prop:profile} gives a positive lower bound once the required ratio is large. Removing the normalization $s_1=1$ proves \eqref{B:eq:main}.
\end{proof}

\subsection{A criterion for one long direction}

The last averaging argument also works for other section profiles. We record the result for a fixed splitting, allowing translations of the transverse sets.
\begin{proposition}\label{B:prop:abel}
Let $V\subset\R^{d-1}\times\R$ be smooth. Suppose almost every nonempty section $V_y$ is a translate of $r(y)K$ for a fixed nonempty bounded open $K\subset\R^{d-1}$ and measurable $0<r(y)\le1$ on the projection of $V$. Suppose the distribution of $r(y)^2$ for Lebesgue measure on the projection has a density $w$ on $(0,1)$ with no endpoint atoms, and
\[
 s\longmapsto \sqrt{(1-s)/s}\,w(s)
\]
has a nonincreasing representative. Then \eqref{B:eq:main} holds for $\Omega=V$, $A=I_{d-1}\oplus L$ for all sufficiently large $L$, with some $\varepsilon>0$.
\end{proposition}
\begin{proof}
Write $g(s)=\sqrt{(1-s)/s}\,w(s)$. For $H(z)=\int_0^1(1-z/s)_+^{1/2}w(s)\dd s$ the negative derivative on $(0,1)$ is
\[
 -H'(z)=\frac12\int_z^1\frac{w(s)}{\sqrt{s}\sqrt{s-z}}\dd s
        =\frac12\int_0^1\frac{g(z+(1-z)t)}{\sqrt{t(1-t)}}\dd t .
\]
The first identity follows almost everywhere by integrating in $z$ and using Tonelli, which also gives local absolute continuity. The last integral is nonincreasing in $z$. Thus $H$ is convex, including at zero by continuity and past one by its nonincreasing behavior and zero extension. Since $H(0)>0$, the weight $F(t)=k H(t/k^2)$ is positive on a neighborhood of zero. The plane-wave comparison is therefore strict and gives a positive profile for this fixed splitting. The sequential proof of Proposition~\ref{B:prop:profile} with only this splitting gives the result.
\end{proof}

\begin{remark}
For example, the criterion on the profile holds for $r(y)=(1-|y|^\beta)^\gamma$ on $(-1,1)$ when $1\le\beta\le2$ and $\gamma\ge1/3$. Put $\theta=1/(2\gamma)$ and $b=1-1/\beta$. Then $w(s)=(2\theta/\beta)s^{\theta-1}(1-s^\theta)^{-b}$. The logarithmic derivative of $g$ is
\[
 \frac{\theta-3/2}{s}-\frac{1}{2(1-s)}
               +b\frac{\theta s^{\theta-1}}{1-s^\theta}\le0 .
\]
Indeed the last ratio is at most $1/(1-s)$ for $\theta\ge1$ by integration. For $\theta<1$, the logarithmic derivative of $(1-s^\theta)/(1-s)=\theta\int_0^1(s+(1-s)t)^{\theta-1}\dd t$ is at least $-(1-\theta)/s$, giving the stated sign since $b\le1/2$. This calculation checks the profile condition only. The all-frequency conclusion still requires the smoothness hypothesis.
\end{remark}

\section{The half-order equivalence}\label{B:sec:half}

\begin{proof}[Proof of Theorem~\ref{B:th:equiv}]
Suppose \eqref{B:eq:riesz} holds. By Proposition~\ref{B:prop:profile} and \eqref{B:eq:section} it remains to check strictness of each profile with $p=1$. Apply \eqref{B:eq:riesz} to the nonempty sections $V_y$ of the bounded smooth convex body $V$ at a fixed $k>0$. We must rule out equality for almost every such $y$.

At equality for a nonempty open convex set $U$ there is at least one eigenvalue below $E=k^2$, and no eigenvalue equal to $E$. Otherwise increasing $E$ by $t>0$ would increase the left side of \eqref{B:eq:riesz} by at least $c_1\sqrt t$ while the right side changes by $O(t)$. Differentiation at this point of contact gives
\begin{equation}\label{B:eq:contact}
 \sum_{\lambda_j(U)<E}(E-\lambda_j(U))^{-1/2}
   =\frac{d}{E}\sum_{\lambda_j(U)<E}(E-\lambda_j(U))^{1/2}.
\end{equation}

Let $b$ denote the top height and $F=\{x:(x,b)\in\overline V\}$. As $y\uparrow b$, the closures of $V_y$ converge in Hausdorff distance to $F$. Indeed compactness gives one inclusion in the limit, and interpolation between $F$ and a fixed interior point gives the other. If $F$ has zero $(d-1)$-dimensional measure, it lies in an affine hyperplane in the transverse space. The section widths in a normal direction tend to zero. The first eigenvalues thus tend to infinity, which already gives strictness on a positive interval of heights.

Otherwise $F^\circ$ is a nonempty open convex set in the transverse space. Volumes and individual Dirichlet eigenvalues tend to those of $F^\circ$ by squeezing the convex sections between dilates about an interior point, using convergence of support functions. The sums have a common finite cutoff. If there were equality on almost every section, it would follow at $F^\circ$ along a sequence $y\uparrow b$. In particular the number of eigenvalues below $E$ is the same for $F^\circ$ and all sufficiently high sections, since $E$ is not an eigenvalue of $F^\circ$.

At every point of $F\times\{b\}$ the outward unit normal is the upward coordinate vector by smoothness and the supporting plane. A common small downward translation of this whole compact face therefore lies inside $V$, by the defining function and the uniform sign of its vertical derivative. Hence $F$ is compactly contained in each sufficiently high $V_y$. Every active eigenvalue weakly decreases under this enlargement and the first strictly decreases, for instance by inclusion of a slightly enlarged homothetic copy of $F^\circ$. Thus the left side of \eqref{B:eq:contact} decreases strictly while the right side increases strictly. Equality cannot also hold on these sections. This proves strictness of the integrated bound and hence assertion 3. Clearly 3 implies 2.

For the converse we adapt the product comparison of \cite[Lemma~5.3 and Proposition~5.1]{FL} to a smooth convex body. Suppose \eqref{B:eq:riesz} fails at some $U,k$. Translate so that $0\in U$. Choose $0<\eta<1$ so small that
\[
 (1-\eta)c_1\sum_j(k^2-\lambda_j((1-\eta)U))_+^{1/2}
       > c_d |U| k^d .
\]
This is possible by dilation and continuity. Write $P=U\times(-1,1)$. There is a smooth convex $\Omega$ with $(1-\eta)P\subset\Omega\subset P$. To see this, take a convex polytope strictly between the two closures, by finite approximation of the support function from inside. If its interior is given by $\max_i l_i(x)<0$ with affine $l_i$, replace the maximum by $t^{-1}\log\sum_i\exp(t l_i(x))+\delta |x|^2$ for large $t$ and small positive $\delta$. The function is strictly convex with negative minimum and regular zero level. Its negative set meets both inclusions.

Apply the last displayed inequality to the transverse sections of $\Omega$ at $|y|<1-\eta$ using domain monotonicity. Their integrated contribution alone exceeds $c_d|P|k^d$. Lemma~\ref{B:lem:bounded} now shows that stretching in the last direction violates P\'olya at $k$ for all sufficiently large stretches. This contradicts assertion 2.
\end{proof}

\section{Smooth stability near a ball}\label{B:sec:stable}

Here we combine the limiting arguments with Theorem~\ref{th:main} on parallel ball sections.
This is the only section of Part~A that uses that theorem.
It gives strict inequality at energy $k^2$ whenever an open set of finite positive volume has empty or open ball sections perpendicular to one fixed axis at almost every height.

\begin{corollary}\label{B:cor:stable}
For every $d\ge3$ there exist a smooth neighborhood of the unit ball, $L<\infty$ and $\eta,\varepsilon>0$ such that \eqref{B:eq:main} holds for every $\Omega$ in that neighborhood and every invertible $A$ for which
\[
 \frac{s_d}{s_1}\ge L \qquad\text{or}\qquad \frac{s_{d-1}}{s_2}\le 1+\eta .
\]
In particular in three dimensions all linear images of every sufficiently small smooth perturbation of a ball satisfy \eqref{B:eq:main}.
\end{corollary}
\begin{proof}
If false, by taking a decreasing countable local base we could choose $\Omega_j$ converging smoothly to the ball, $s_1=1$, and either $s_d\ge j$ or $s_{d-1}/s_2\le 1+1/j$, with normalized deficits below $1/j$ at some $k_j>0$. Pass to subsequences so the singular values and frequencies have extended limits and the orthogonal factors converge. The zero frequency limit is impossible by the common slab bound.

If the largest singular value diverges, the high-frequency limit is strictly positive by Theorem~\ref{B:th:joint} and \eqref{B:eq:edge}. Any finite positive limiting frequency gives a strictly positive profile by Lemma~\ref{B:lem:bounded} and the ellipsoid case of Theorem~\ref{B:th:main}, since the limiting section family before the diverging stretches comes from an ellipsoid.

If all singular values stay bounded, the images converge smoothly to an ellipsoid with all intermediate semiaxes equal. At diverging frequencies Lemma~\ref{B:lem:stretch-local} for a limiting ellipsoid applies on finitely many fixed charts. The normalized deficit again tends to a positive number.

Finally consider a finite positive limiting frequency. In an eigenbasis for the defining quadratic form of the limiting ellipsoid choose a unit vector in the span of the two extreme eigenvectors with quadratic value equal to the common middle eigenvalue. Together with the middle eigenvectors this gives a hyperplane on which the form is scalar. Completing the square on its translates gives ball sections. This is the construction and strict bound of Corollary~\ref{cor:ell}. The closed count is upper semicontinuous under this convergence, including when the limiting frequency is an eigenfrequency. Indeed smooth convergence encloses the images in dilates of the limiting ellipsoid by factors tending to one, and the limiting spectrum is discrete. Volume converges as well. This last case also contradicts the choice of the sequence.
\end{proof}

The neighborhood and constants in this corollary are qualitative. For $d\ge4$ we have no all-energy assertion for an arbitrary ellipsoid of intermediate aspect ratio and widely separated middle axes. Theorem~\ref{B:th:equiv} leaves the half-order inequality open in general dimension.

\section{Polytopes with a bounded number of facets}\label{B:sec:poly}

\begin{proof}[Proof of Theorem~\ref{B:th:poly}]
Up to translation write $D=A\Omega$ with $B_1\subset\Omega\subset B_R$
for a dimensional $R$, using balls centered at zero. Indeed send a
maximum-volume simplex in $\overline D$ to a fixed regular simplex
of inradius one. All barycentric coordinates on the transformed body
have absolute value at most one, by replacing one vertex at a time.
Normalize $s_1=1$ as before. Now $1\le r(D)\le R$ by the ball inclusion
and the shortest width bound, and $\operatorname{diam}(D)$ is comparable
to $s_d$. Also $|\partial D|/|D|$ is bounded above and below by positive
dimensional constants. Use the divergence theorem with the position
vector for the upper bound, since $x\cdot\nu\ge1$ on the facets.
For the lower bound use the field $x_1 e_1$ along the shortest axis
and $|x_1|\le R$ in corresponding output coordinates. Thus it suffices
for \eqref{B:eq:polyweyl} to prove \eqref{B:eq:joint} at $k\to\infty$ alone
in this normalization.

\smallskip
\noindent\emph{A flat patch estimate.}
Use the definition \eqref{B:eq:local-discrepancy} also on polytopes.
If the patch with a fixed margin is free or agrees with a half-space,
\eqref{B:eq:patch-basic} holds directly. Here are details that avoid
any boundary regularity requirement elsewhere. The localized symmetric
cosine traces agree at small times with those of the model by finite
propagation for the Dirichlet wave, which follows from the local wave
energy inequality on backward cones (the zero trace gives no wall
flux, or use the Lipschitz cone cutoff in the weak energy identity).
The model spectral density at positive frequency $s$ is bounded by
$C s^{d-1}\int_D\psi^2$ by the free formula and odd reflection.
Using a fixed small Fourier support for the smoothing as in
Lemma~\ref{B:lem:stretch-local}, the smoothed counts agree and positivity
bounds the sharp count difference by $C k^{d-1}\int_D\psi^2$.
Indeed the mass in a fixed small interval about any frequency $s$ is
bounded by $C(1+|s|)^{d-1}\int_D\psi^2$ for both measures by the
convolved density, and the smoothing tails are summable.

In the half-space $x_d>0$ the reflected part of the sharp model count is
\[
 -\frac{\omega_{d-1}k^{d-1}}{(2\pi)^d}
  \int_{-k}^k(1-u^2/k^2)^{(d-1)/2}
       \int_0^\infty W(t)\cos(2tu)\dd t\dd u ,
 \qquad W(t)=\int_{\R^{d-1}}\psi(x',t)^2\dd x' .
\]
The cosine integral is $O_\psi((1+u^2)^{-1})$ by two integrations by
parts. Removing the weight and extending to the line costs
$O_\psi(k^{-1})$ inside the prefactor, using
$1-(1-v^2)^{(d-1)/2}\le C_d v^2$ for $|v|\le1$.
Fourier inversion of the even extension gives $\pi W(0)/2$ for the
remaining integral over the line. This gives precisely the surface
term of \eqref{B:eq:local-discrepancy} and proves the patch bound.

\smallskip
\noindent\emph{Uniform treatment of the edges.}
As in Section~\ref{B:sec:high-sum} write a sequence as
$D_j=B_j U_j$, $B_j=I_m\oplus L_j$, absorbing the rotations and
bounded stretches into $U_j$. Here $0\le p=d-m<d$.
All $U_j$ contain the unit ball and are contained in a fixed larger
ball. After passage to a subsequence their closures converge in
Hausdorff distance to the closure of a polytope $U$. Indeed pass to
limits of the bounded lists of unit facet normals and offsets, all
offsets bounded below by one. Closed intersections then converge
by testing slightly contracted points. In particular the boundaries
converge as well.

Let $S_j$ be the union of the closed faces of codimension at least two
of $\overline U_j$. There are at most $2^M$ faces. By compactness,
after fixing their number and taking a subsequence, the individual
faces in this list converge to compact convex sets in $\partial U$,
each of dimension at most $d-2$ by convergence of enclosing affine
planes. Denote the union of their limits by $S$. Keep even the pieces
lying inside a single limiting facet. Uniformly, the ambient volume
within distance $t\le1$ of $S_j$ is $O(t^2)$, by the same plane bound.

In original coordinates a ball about $x\in\overline U_j$ of radius
$c\min(1,\dist(x,S_j))$ sees at most one facet for sufficiently small
fixed $c$. Indeed radial projection between $\partial U_j$ and the
unit sphere is uniformly bi-Lipschitz. Its inverse has radial factor
equal to the reciprocal of the convex gauge of $\overline U_j$ on
the sphere, which is bounded away from zero and Lipschitz by the
ball inclusions. Two nearby wall points can thus be joined along
the boundary by a path of length at most a constant times their
distance. Between different facet interiors it must meet $S_j$.
This also proves that away from $S$ the limiting walls are locally
flat with smooth convergence there, since on a smaller ball a single
plane separates the two sides and the sets converge.

Set
\[
 g_j(X)=\max\big(k_j^{-1},\min(1,\dist(B_j^{-1}X,S_j))\big).
\]
This is $1$-Lipschitz. Use the disjoint balls and squared partition of
Section~\ref{B:sec:high-sum} with this scale and a sufficiently small
radius factor. Where $g_i>k_j^{-1}$ the enlarged patches after scaling
are free or flat with a fixed margin, giving \eqref{B:eq:rough-chart}.
At the floor $g_i=k_j^{-1}$ the discrepancy is $O(1)$ by
\eqref{B:eq:local-heat} and the bound on the area of at most $M$ planar
pieces in a wavelength ball. For $k_j^{-1}\le t<1/4$, the
\emph{full} disjoint balls with $t\le g_i<2t$ have preimages within
distance $3t$ of $S_j$. Their number is $O((\det L_j)t^{2-d})$.
Summing dyadically gives
\[
 \sum_{g_i<\delta}g_i^{d-1}\le C(\det L_j)\delta,\qquad 0<\delta<1/4 .
\]
This argument requires no interior volume fraction at corners.

\smallskip
\noindent\emph{Limits away from edges.}
For $p>0$ project onto the $p$ long coordinates and exclude the
boundary of the projected closed body. For each facet of $U$ and each
individual piece of $S$, also exclude its projection if that projection
has dimension less than $p$. The excluded set is compact and null. Discard the
centers at scale at least $\delta$ within projected preimage distance
$\tau$ of this set. Their cost satisfies \eqref{B:eq:critical-cost}
using the full disjoint balls, since the preimages are bounded and
their projected diameters tend uniformly to zero.

Pass to any sequence of retained centers with preimages converging
to $(x_0,y_0)$. For $p>0$ the limiting transverse section $U_{y_0}$
is a nonempty open polytope. Indeed $y_0$ is interior to the
projection, so the fiber meets the interior by convexity. Each
limiting piece of $S$ in this fiber has dimension at most $m-2$,
by the projection rank on its affine span. When $m=1$ these
intersections are empty. The translated local limit is
$(U_{y_0}-x_0)\times\R^p$. Interior compact sets and compact sets
outside the closure have the asserted eventual membership by
convergence in the original coordinates. Boundary convergence is
smooth off the indicated pieces times $\R^p$. In fact there the
original wall is locally a single convergent plane with nonzero
transverse normal component, and translation and stretching give
convergence to the corresponding vertical plane. For $p=0$ use $U$
up to translation and the exceptional set $S$ directly. In both
cases the support of the translated cutoff and a fixed margin
avoid the exceptional set by the scale choice.

The proof of Lemma~\ref{B:lem:stretch-local} now applies to these
cutoffs. To detail the changes, almost every interior trajectory
misses the exceptional pieces at all finite impacts. A first flight
hitting a piece is null by its codimension, parametrizing by the hit
point, direction and flight time. Apply preservation of flux to
subsequent flights as in that lemma, with the same integrable bound
on collision counts in the bounded transverse table. For a bounded
polytope, unfold any nonempty finite list of facet reflections.
A phase return of length $\ell>0$ gives an affine isometry
$x\mapsto Qx+a$ with $Q\omega=\omega$ and
$x+\ell\omega=Qx+a$. For $Q\ne I$ the fixed directions form a null
set, and for $Q=I$ the nonzero translation must point along the
flight. There are countably many lists. This argument concerns
bounded tables of dimension at least two. For cylinders the
constant axial velocity already excludes almost every return.

For each fixed time window retain a compact set of regular initial
data as before. Each chosen itinerary stays away from the exceptional
pieces, including at the impacts, so only smooth convergence near
the regular flights and hits is needed. At a flat wall the reflected
solution is given locally by odd reflection. All spatial cutoffs
of the wave construction can be supported away from the edges.
The residual wave estimate uses only the nonnegative self-adjoint
Dirichlet operator and hence remains valid with corners elsewhere.
The strip on the initial patch uses the flat estimate just proved.
This yields $o(k_j^{d-1})$ uniformly per retained patch by the
same contradiction argument. There are $O_\delta(\det L_j)$ such
patches, by the volume of the full preimages. Summing and removing
first $\tau$ and then $\delta$ proves \eqref{B:eq:polyweyl}.

\smallskip
\noindent\emph{The three-dimensional bound.}
Continue with $s_1=1$. A failure of \eqref{B:eq:polygap} would give
a sequence with $\max(|D_j|k_j^3,\operatorname{diam}(D_j)/r(D_j))$
tending to infinity and
\[
 (1+k_j r(D_j))\left(c_3-\frac{N_{D_j}(k_j)}{|D_j|k_j^3}\right)
 <1/j .
\]
Pass to a limiting frequency in $[0,\infty]$. At zero use the common
slab bound. At infinity use \eqref{B:eq:polyweyl} and the surface
lower bound above. In the remaining case $s_d\to\infty$ necessarily.
Apply the proof of Lemma~\ref{B:lem:bounded} to $V_j=U_j$, $V=U$. Its brackets require
only eventual inclusion of interior compact sets and outer containment
in arbitrarily small neighborhoods. Over the interior of the
projection the closure of each section equals the section of the
closure by interpolation with an interior point of that fiber.
The transverse sections are Lipschitz polytopes, sufficient to
identify the Dirichlet space of the outer limit. The projection
boundary is null. This proves the same limit. With two long axes
\eqref{B:eq:section} is strict by convexity of the spectral test,
and with one it is strict by the planar convex bound and integration
as in Section~A6. The resulting positive limiting unweighted deficit
is again a contradiction.

Finally take $k=(j/(c_3|D|))^{1/3}$. For every $j\ge c_3 C$ the
bound \eqref{B:eq:polygap} gives $N_D(k)<j$, hence $\lambda_j(D)>k^2$.
This proves the uniform index assertion.
\end{proof}

\clearpage
\phantomsection\addcontentsline{toc}{section}{Part B. Cartesian products}
{\centering\Large\bfseries Part B. Cartesian products\par}\bigskip
\setcounter{section}{0}\setcounter{theorem}{0}\setcounter{equation}{0}
\renewcommand{\thesection}{B\arabic{section}}\renewcommand{\theHsection}{B\arabic{section}}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\polya}{P\'olya}
\newcommand{\ee}{\mathrm e}

\section{Counting on Cartesian products}

In Part~B the argument of $N_U$ is again the energy, as in Sections~1--5. The frequency is $k$, so the energy is $k^2$. We allow open factors of finite positive volume without boundedness or regularity.

For a nonempty open set $U\subset\R^d$ of finite volume, let $\lambda_j(U)$ denote the eigenvalues of the Dirichlet Laplacian $H_U$, in increasing order with multiplicity. Put
\[
 N_U(t)=\#\{j:\lambda_j(U)\le t\},\qquad
 L_{\gamma,d}=\frac{\Gamma(1+\gamma)}{(4\pi)^{d/2}\Gamma(1+\gamma+d/2)},
 \qquad L_d=L_{0,d}.
\]
The form domain is $H^1_0(U)$. Compactness into $L^2(U)$ follows by local Rellich and the uniform smallness of the $L^2$ tails using Sobolev embedding into some $L^a$ with $a>2$. All eigenvalues are positive, since a zero-energy function extends by zero to a constant in $L^2(\R^d)$. The Dirichlet conjecture of \polya\ asks for $N_U(k^2)\le L_d |U| k^d$ at every $k>0$. Write
\[
 E_0(U,k)=|U|-\frac{N_U(k^2)}{L_d k^d},\qquad
 E_\gamma(U,k)=|U|-\frac{\sum_j(k^2-\lambda_j(U))_+^\gamma}
                            {L_{\gamma,d}k^{d+2\gamma}}\quad(\gamma>0).
\]
For $s>0$ define
\[
 D_U(s)=\min_{v\in H^1_0(U)}
       \int_U(|1-v|^2+s|\nabla v|^2)
      =|U|-\langle\1,(I+sH_U)^{-1}\1\rangle .
\]
Here $\1$ is constant one on $U$. The minimizer is the resolvent applied to $\1$ by the weak equation. Thus $D_U(s)$ is the expected heat content lost at an exponential time of mean $s$, by integrating the Dirichlet heat semigroup. It is strictly positive.

\begin{theorem}\label{N:th:many}
Let $U=\prod_{i=1}^n U_i$, where $U_i\subset\R^{d_i}$ is open of finite positive volume and $d_i\ge1$. Put $d=\sum_i d_i$. If $n\ge16$, then at every frequency $k>0$,
\[
 E_0(U,k)\ge \frac{1}{1000}\, D_U\left(\frac{d}{12k^2}\right)>0.
\]
\end{theorem}

The sets may have different shapes, dimensions and scales. For example they can be copies of the same arbitrary finite-volume open set at independently chosen scales. The bound includes disconnected and unbounded factors. The number 16 is sufficient. We do not claim it is optimal.

For two factors Laptev \cite[Theorem 2.8]{NLaptev} proved the conjectured bound when one factor of dimension at least two satisfies it and the other has finite volume. The usual argument sums over the second factor and applies the sharp Riesz inequality at order at least one. For quantitative refinements, Larson \cite[Corollary 1.2]{NLarson} treats a convex factor with a \polya\ factor of dimension at least three, and Jiang and Lin \cite[Theorem 2.3]{NJL} treat a one-dimensional factor with a \polya\ factor. We give a remainder in both factors and a stability result. Our second theorem also specifies what one would have to control in a search for a counterexample with few factors.

\begin{theorem}\label{N:th:two}
Let $A\subset\R^p$ and $B\subset\R^q$ be open of finite positive volumes, $p\ge2,\ q\ge1$. For $k>0$ write $d=p+q$, $s=d/(12k^2)$ and
\[
 X=|B|D_A(s),\qquad Y=|A|D_B(s).
\]
If $E_0(A,u)\ge0$ for $0<u\le k$, then $E_0(A\times B,k)\ge(X+Y)/17$. More generally
\begin{equation}\label{N:near}
 E_0(A,u)\ge-\frac{E_1(A,u)}{2000}\quad(0<u\le k)
 \quad\Longrightarrow\quad
 E_0(A\times B,k)\ge\frac{X+Y}{24}.
\end{equation}
If $q\ge2$, without any spectral hypothesis,
\[
 E_0(A\times B,k)\ge\max\{X-15Y,\,Y-15X\}.
\]
\end{theorem}

The two quantities satisfy $\max(X,Y)\le D_{A\times B}(s)\le X+Y$ by multiplication of the fractions of heat remaining at each time. Thus, in the classes giving strict positivity in Theorems~\ref{N:th:many} and~\ref{N:th:two}, the loss controls the deficit from below with an absolute constant. For the last estimate of Theorem~\ref{N:th:two}, if $X\ge15Y$ then Proposition~\ref{N:prop:balance} gives $E_0(A\times B,k)\ge X-14.9Y\ge X/150\ge D_{A\times B}(s)/160$. The case $Y\ge15X$ follows by exchanging the factors. The reverse bound with factor 32 holds on every open set of finite volume by \cite[Corollary 8.3]{NMeans}.

He and Wang \cite[Theorems 1.1 and 1.2]{HW} prove Dirichlet and Neumann inequalities for sufficiently thin products. Here we use the numbering of \href{https://arxiv.org/abs/2402.12093v3}{arXiv:2402.12093v3}. Their preprint treats bounded domains with a Lipschitz thin factor of dimension at least two or a thin interval, and a piecewise smooth second factor. Their Remarks~3.1 and~7.2 discuss explicit scales in special cases. For a one-dimensional first factor and a second factor of finite perimeter, \cite[Corollary B9.2]{NPhase} already gives the strict Dirichlet bound after sufficient contraction, by taking the axis of the first factor. For Dirichlet eigenvalues we give an explicit sufficient scale without regularity of the thin factor.

Write $\omega_p$ for the volume of the unit ball in $\R^p$ and
\[
 h(A)=\inf_{0\ne f\in C_c^\infty(A)}
            \frac{\int_A|\nabla f|}{\int_A |f|}.
\]
For a unit vector $e\in\R^q$ let $P_e(B)$ be the integral over heights of the distributional perimeters, in $e^\perp$, of $\{y\in e^\perp:y+te\in B\}$. These perimeters are measurable by the divergence definition using a countable dense test family.

\begin{theorem}\label{N:th:thin}
Let $A\subset\R^p$ and $B\subset\R^q$ be open of finite positive volumes, $p\ge1$, $q\ge2$. If for some $e$ as above
\[
                 h(A)\ge 32 P_e(B)/|B|,
\]
then at every $k>0$,
\[
         E_0(A\times B,k)\ge \frac{|B|}{8}D_A\left(\frac{p+q}{12k^2}\right)>0.
\]
In particular the conclusion applies with $A$ replaced throughout by $aA$ whenever $P_e(B)<\infty$ and
\[
             0<a\le p\left(\frac{\omega_p}{|A|}\right)^{1/p}
                            \frac{|B|}{32 P_e(B)} .
\]
\end{theorem}

This includes every bounded open $B$ with almost all these sections convex or empty, since convex sections have perimeter bounded by that of a common enclosing ball in $e^\perp$. The full perimeter may be infinite, for example for infinitely many disjoint parallel slabs with a common bounded convex base, positive gaps and summable lengths. We give no Neumann estimate.

The main idea of Theorem~\ref{N:th:many} is to select the factor losing the smallest fraction of its heat content at one time scale determined by the \emph{total} dimension. Separation turns the remaining factors into a Riesz mean. We keep the fraction of heat remaining there in both moments needed to charge the single-factor error. This matters even when the total loss is close to the volume.

\section{One factor at the time scale of the product}

We use estimates of \cite{NMeans}. First, for $V\subset\R^b$ open of finite positive volume, $\gamma\ge1$, $u,r>0$ and $s_\gamma=(b+2\gamma)/(12u^2)$, Theorem 3.2 there gives
\begin{equation}\label{N:heat}
       D_V(s_\gamma)\le E_\gamma(V,u)
                    \le (1+6s_\gamma/r)D_V(r).
\end{equation}

\section{A transverse Fourier estimate}

We refine the estimate in \cite[(4.6)]{NMeans}. Its phase method goes back to Blanchi \cite[Lemma 4 and Proposition 5]{B} via \cite[Proposition 2.3, Lemma A3.1 and the proof of (B2.1)]{NPhase}. The argument below uses the same phase inequality, commutator and joint restriction of the trial space as Section 4 of \cite{NMeans}. We change the coefficients of the joint restriction and keep the inverse of the kinetic matrix in the positive index. This compensates part of the trace cost of the kinetic change.

We use unitary Fourier transforms with phase $-\xi\cdot x$. For $n\ge1$, $p,z\in\R^n$ put
\[
 f(p)=\sqrt{(1-|p|^2)_+},\quad \delta(p)=|1-|p|^2|,\qquad
 J_n=\int_{\R^n} f(p)\dd p=(2\pi)^n\pi L_{n+1}.
\]
Let $I_-(z),I_+(z)$ be the integrals of $|f(p+z)-f(p)|^2/\sqrt{\delta(p)}$ over $|p|<1$, $|p|>1$, respectively, and $I_0(z)=\int_{|p+z|>1}f(p)\dd p$. Define
\[
         W_n(z)=\tfrac52 I_-(z)-\tfrac32 I_0(z)+\tfrac{5\pi}{3\sqrt 2}I_+(z).
\]
These functions are bounded and continuous by local integrability at the sphere, dominated convergence on bounded displacement sets and the compact support of $f$. Also $I_-\ge I_0$.

\begin{lemma}\label{N:weighted}
For every open $B\subset\R^q$ of finite positive volume, $q=n+1\ge2$, and every axis with perpendicular frequency projection $\xi_\perp$, we have at each $t>0$
\[
 -E_0(B,\sqrt t)\le\int_{\R^q}
              \frac{W_n(\xi_\perp/\sqrt t)}{J_n}|\widehat{\1_B}(\xi)|^2\dd\xi .
\]
\end{lemma}

\begin{proof}
Work first at energy one on bounded $B$. Take a finite real space of compact smooth Dirichlet trials strictly negative for energy minus mass. In the axial variable $a$ subdivide an enclosing interval into pieces shorter than half the common support margin. Use on each piece $I$ the transverse section $S$ at a representative height, so the trials throughout the closed piece have support inside $S$ with margin.

Let $\chi=\1_S$, $J$ be restriction to $S$, and $J^*$ zero extension. On $\R^n$ let $F$ be the multiplier $f$, $P$ the projection to the frequency unit ball, $M=1-P$, $C=[F,\chi]$, and let $T=JFJ^*$. Write $\delta(D)$ for the multiplier $\delta(p)$. The positive trace class operator $T$ has trace $\pi L_q |S|$ by plane-wave integration. In the joint estimate of \cite[Section 4]{NMeans} impose
\[
  \frac53\sum_I\int_I\|CMu\|^2\dd a
        \le \tfrac12\|M\partial_a u\|^2+\|\delta(D)^{1/2}Mu\|^2
\]
on the original zero-extended inputs. The codimension multiplied by $\pi$ is bounded by
\[
 \sum_I\frac{|I|}{(2\pi)^n}
               \int_{\R^n}\frac{5\pi}{3\sqrt2}I_+(z)|\widehat\chi(z)|^2\dd z .
\]
Indeed take the Fourier input $(\omega^2/2+\delta(p))^{1/2}\widehat u(\omega,p)$ on $|p|>1$, where $\omega$ is axial frequency. The map to the outputs $CMu$ on the pieces has kernel
\[
 \frac{\1_I(a)e^{ia\omega}}{\sqrt{2\pi}}\,
 \frac{(f(p')-f(p))\widehat\chi(p'-p)}
      {(2\pi)^{n/2}(\omega^2/2+\delta(p))^{1/2}} .
\]
For its squared Hilbert--Schmidt norm integrate in $\omega$ using $\int(\omega^2/2+\delta)^{-1}\dd\omega=\pi\sqrt2/\sqrt\delta$. Remove right singular directions with squared singular values above $3/5$. The spaces respect conjugation for real inputs. The kernel identity follows by frequency truncation and $L^2$ convergence.

Use on each piece the modified form with kinetic matrix $K=I-JMJ^*/2$ and potential
\[
  L'[v]=\|v\|^2-\|\nabla v\|^2+\|\delta(D)^{1/2}Mv^0\|^2
             -\tfrac53\|CMv^0\|^2,\qquad v^0=J^*v .
\]
Thus $\sum_I\int_I(K[\partial_a u]-L'[u])$ is strictly negative on nonzero retained trials. We have $K\ge I/2$. Since $Cv^0=(1-\chi)Fv^0$, $MCM=0$, and $MCPv^0=-MJ^*Tv$, splitting the two output projections gives
\begin{equation}\label{N:output}
 (L'-T^2)[v]\le\|MJ^*Tv\|^2+\tfrac52\|PCPv^0\|^2 .
\end{equation}
Indeed on the $P$ output use Young's inequality with coefficients $5/2$ and $5/3$.

We recall the finite transfer used to derive \cite[(4.6)]{NMeans}. Interpolate the retained trials linearly on finer meshes, keeping their traces at the original cuts. Strict negativity and dimension persist by form continuity. Fix this mesh. Use finite transverse spaces $X\subset H^1_0(S)$ containing the nodal slices, and the spans of the original traces as junction spaces. With $i:X\to L^2(S)$ inclusion and subscript $X$ denoting compression, take
\[
      D_0=T_X+\rho I,\qquad \|(1-ii^*)T\|\le\rho,
                         \qquad \rho\dim X\longrightarrow0 .
\]
To achieve this, adjoin arbitrarily accurate $L^2$ approximants to the leading $j$ eigenvectors of $T$ and take $\rho$ the maximum first omitted eigenvalue over the finite list plus $j^{-2}$. Trace summability gives the limit and $D_0^2\ge (T^2)_X$ by the squared norm of the omitted output. Empty spaces can be ignored.

Change positions by $K_X^{1/2}$ and use metric $K_X^{-1/2}D_0K_X^{-1/2}$ in the finite phase bound of \cite[Section 4]{NMeans}. Its pullback to the physical traces is the same ambient $F$ plus $\rho I$ at both sides. The stationary endpoint form has the same pullback under the change of positions, so there is no switching cost. The bound for $\pi$ times the retained dimension is the sum over pieces of length times
\begin{equation}\label{N:finite}
 \operatorname{Tr}K_X^{-1}D_0+
 \operatorname{Tr}\left[
    D_0^{-1/2}\big((L')_X-D_0 K_X^{-1}D_0\big)D_0^{-1/2}\right]_+ .
\end{equation}
Indeed the index in the metric at parameter $s$ is by congruence the positive index of $(L')_X-D_0K_X^{-1}D_0-sD_0$. Integration over $s>0$ gives exactly the second term before any estimate of $K_X^{-1}$.

Write $B_0=MJ^*i$, $S_0=(2I-B_0B_0^*)^{-1}$, $A=B_0D_0^{1/2}$. Then $0<S_0\le I$ and $K_X^{-1}=I+B_0^*S_0B_0$. The first term of \eqref{N:finite} is
$\operatorname{Tr}D_0+\operatorname{Tr}A^*S_0 A$.
By \eqref{N:output} the operator in square brackets is bounded above by
\[
   E^*E-A^*S_0 A+\tfrac52 Z^*Z,\quad
      E=MJ^*TiD_0^{-1/2},\qquad Z=PCPJ^*iD_0^{-1/2}.
\]
Since $\|Ti-iD_0\|\le2\rho$ and $D_0\ge\rho I$, we have $\|E-A\|_{\rm HS}\le2\sqrt{\rho\dim X}$. Also $\|A\|_{\rm HS}^2\le\operatorname{Tr}D_0=O(1)$ for the fixed section. Thus replacing $E^*E$ by $A^*A$ costs $o(1)$ in trace norm. The resulting upper operator $A^*(I-S_0)A+\tfrac52 Z^*Z$ is nonnegative. By the variational characterization of the trace of the positive part its trace bounds the positive trace up to $o(1)$. Adding the first term of \eqref{N:finite} leaves at most
\[
           \operatorname{Tr}D_0+\|A\|_{\rm HS}^2+\tfrac52\|Z\|_{\rm HS}^2+o(1).
\]
The middle squared norm tends to $\operatorname{Tr}(JMJ^*T)$ by trace-norm convergence of the extended compressions. The last squared norm is at most $\|PCP\delta(D)^{-1/4}\|_{\rm HS}^2$ since $\delta(D)^{1/4}PJ^*iD_0^{-1/2}$ is contractive by $T_X\le D_0$. In the Fourier kernels these two contributions before the coefficient $5/2$ have weights $I_0$ and $I_--I_0$, respectively, against $(2\pi)^{-n}|\widehat\chi(z)|^2\dd z$. The first uses $\|M\chi F^{1/2}\|_{\rm HS}^2$ and the second the commutator kernel above.

Together with the codimension this gives the stated $W_n$. Choose representatives before imposing conditions by the resulting measurable bound
$\pi L_q|S|+(2\pi)^{-n}\int W_n|\widehat\chi|^2$ at most its piece average. Plancherel in the axial variable yields the claim for strict counts by density. Dilate for general $t$, exhaust unbounded sets by intersections with increasing balls using compact trials and $L^2$ convergence of indicators, and pass down in energy by bounded continuity of $W_n$ to include ties.
\end{proof}

Put $R_0=3/5$. Let $\rho$ be the sum of the pushforward of $8.6u^2\dd u$ on $0<u<R_0$ by $r=u^4$ and a point mass of size $4.9$ at $r=1/2$. Its mass and two moments are
\begin{align*}
 m&=\int \dd\rho=5.5192,\qquad
 m_-=\int r^{-1/2}\dd\rho=8.6R_0+4.9\sqrt2<12.1,\\
 m_+&=\int r^{1/2}\dd\rho=8.6R_0^5/5+4.9/\sqrt2<3.61 .
\end{align*}
All terminating decimals denote exact rationals.

\begin{lemma}\label{N:scalar}
For $x\ge0$,
\[
    \frac{W_1(x)}{\pi/2}\le \int\frac{x^2}{x^2+r}\dd\rho(r).
\]
\end{lemma}
\begin{proof}
Both sides vanish at zero. For $x\ge2$ one has $I_-=I_0=\pi/2$ and $I_+$ decreases by translating the integration variable. The right side increases there, so it suffices to reach $x=2$ by continuity from below. Consider $0<x<2$. Put
\[
 A(x)=\frac{(5/2)I_-(x)-(3/2)I_0(x)+(5\pi/2)x^2}
                            {\sqrt2\,x^{3/2}} .
\]
We claim that $A$ has a power series in $x$ with nonnegative coefficients. In fact $I_0(x)=\int_0^x\sqrt{2r-r^2}\dd r$ has expansion
$\sqrt2 x^{3/2}(2/3-x/10-\cdots)$ with all nonconstant coefficients in parentheses negative. Differentiating the formula for $I_-$ in the proof of \cite[(5.2)]{NMeans} gives
\[
 I_-'(x)=4\sqrt{2x-x^2}-2x\arccos(x-1),\qquad
 I_-'''(x)=\sqrt2 x^{-3/2}(x-1)(1-x/2)^{-1/2}.
\]
The series of $(x-1)(1-x/2)^{-1/2}$ has constant term $-1$ and all further coefficients positive since the coefficients of $(1-x/2)^{-1/2}$ decrease. Integration gives $I_-+\pi x^2=\sqrt2 x^{3/2}(8/3+2x/5+\cdots)$ with all further coefficients positive, the quadratic term fixed by $I_-'$. Since $A(2)=21\pi/8$, positivity and continuity give
\[
 A(x)\le\frac{17}3+\frac{23}{20}x+
       \frac14\left(\frac{21\pi}8-\frac{17}3-\frac{23}{10}\right)x^2 .
\]
For $0\le t\le2$, convexity gives $(1+t/2)^{-1/2}\le1-0.146t$. Hence
\[
 I_+(x)=\int_0^x\frac{(x-t)(2-x+t)}{\sqrt{2t+t^2}}\dd t
 \le\frac{4\sqrt2}{3}x^{3/2}
       \left(1-\frac{2x}5-0.146\left(\frac x5-\frac{2x^2}{35}\right)\right).
\]
Substitution using $3.14159<\pi<3.14160$ and $\sqrt2<1.41422$ gives
\[
 \frac{W_1(x)}{(\pi/2)x^{3/2}}\le 9.55-5\sqrt x-0.87x+0.101x^2 .
\]
Write $z=\sqrt x$, $v=z^4$ and $D(z)=9.55-5z-0.87z^2+0.101z^4$. We need only bound $z^3D(z)$ from above by the proposed integral.

For $0<z\le1/2$, extending the density to $u>0$ gives $8.6\pi z^3/(2\sqrt2)>9.55 z^3$ by the beta integral. For $u\ge R_0$ use
\[
 (1+v/u^4)^{-1}\le 1-\frac{v/u^4}{1+v/R_0^4}.
\]
Subtracting the resulting upper bound on the tail and adding the atom gives a lower bound
\[
 9.55z^3+v\left(-\frac{8.6}{R_0}
     +\frac{8.6}{5R_0}\frac v{R_0^4+v}+\frac{4.9}{1/2+v}\right).
\]
The parenthesis exceeds $-5$ at $0,1/16$ and has no interior minimum there since the sign of its derivative is that of a positive multiple of $((1/2+v)/(R_0^4+v))^2$ minus $4.9$. This suffices.

For $1/2\le z\le\sqrt2$, the continuous mass is $0.6192$ and its normalized mean of $r$ is $3R_0^4/7<0.056$. Jensen's inequality bounds the proposed integral below by
\[
              0.6192\frac{v}{v+0.056}+4.9\frac{v}{v+1/2}.
\]
Clearing denominators and dividing by $z^3$ reduces the claim to
\[
 P(z):=z(5.5192z^4+0.584)-D(z)(z^8+0.556z^4+0.028)>0.
\]
We include a rational check. For $[a,b]=[1/2,1]$ and $[1,3/2]$ expand $(1+y)^{12}P((a+by)/(1+y))$. Its coefficient of $y^i$ divided by $\binom{12}i$ is
\[
  \sum_{\ell=0}^i\frac{\binom i\ell}{\binom{12}\ell}
             (b-a)^\ell \sum_{j=\ell}^{12}\binom j\ell a^{j-\ell}[z^j]P .
\]
These numbers are positive for $0\le i\le12$. Here are details for checking signs. On the first interval round the coefficients of $10000P(t/2)$ down to
\[
 (-2674,3620,60,0,-3321,2593,75.5,0,-375.3,97.5,8.4,0,-0.25).
\]
In the expansion of this lower polynomial in $t-1$ the first four coefficients are positive with sum $4755.75$. The later negative ones have total magnitude $6057.5$. For $3\le i\le10$ the binomial weight at four is at most $7/9$ times that at three, and weights decrease. This proves positivity through $i=10$. For the last two use the positive value at $t=2$ and negative derivative there, since the penultimate normalized coefficient is the value minus one twelfth of this derivative. On the second interval round the monomial coefficients of $10000P(t)$ down to integers. Its expansion at one starts $1139,-4416,19060$ and the coefficients at degrees three through eight are positive, the eighth exceeding the total magnitude of the remaining terms. The corresponding normalized coefficients are therefore at least $1139-2208i/12+4765i(i-1)/132>0$. This proves both signs and the lemma.
\end{proof}

\section{The free resolvent and its gradient}

Fix $d\ge q\ge2$, set $s=d/12$ and let $v$ minimize the loss on an open set $B\subset\R^q$ of finite positive volume. Write
\[
   F=\int_B(1-v)^2,\qquad G=s\int_B|\nabla v|^2,\qquad
   B_s(l)=\int_{\R^q}\frac{sl^2|\xi|^2}{1+sl^2|\xi|^2}
                        |\widehat{\1_B}(\xi)|^2\dd\xi .
\]

\begin{lemma}\label{N:joint}
For $l>0$,
\[
          B_s(l)\le\tfrac12\left(F+\sqrt{F^2+4l^2 FG}\right).
\]
\end{lemma}
\begin{proof}
Use $w=(1-sl^2\Delta)^{-1}\1_B$ on the full space and $\phi=2v-v^2$ extended by zero. By truncation $0\le v\le1$, so $\phi$ is an admissible $H^1$ test. Plancherel and the weak equation for $w$ tested with $\phi$ give
\[
 B_s(l)=\int_B(1-w)
       =\int_B\left((1-v)^2(1-w)+2s l^2(1-v)\nabla v\cdot\nabla w\right).
\]
Take $Z$ conditionally Gaussian of mean zero and covariance $2s l^2 T I$ given a unit exponential variable $T$. Its characteristic function is $(1+sl^2|\xi|^2)^{-1}$. For a unit vector $e$,
\[
   w(u)=\E\1_B(u-Z),\qquad
   l\sqrt{s}\,\partial_e w(u)=-\E\big[\1_B(u-Z)H\big],
       \qquad H=\frac{e\cdot Z}{2l\sqrt{s}\,T}.
\]
The Gaussian derivative norms in $L^1$ are integrable over $T$ since $\E T^{-1/2}<\infty$. The identities hold in all directions off one null set by taking coordinate derivatives. Mixing the conditional density $\sqrt{T/\pi}\exp(-Th^2)$ against $\ee^{-T}\dd T$ gives $H$ density $1/(2(1+h^2)^{3/2})$.

At each point choose $e$ along $\nabla v$, taking any direction at a zero. With $a=(1-v)^2$, $b=2l\sqrt{s}(1-v)|\nabla v|$ the integrand becomes, since $\E H=0$,
\[
   \E[(1-\1_B(u-Z))(a+bH)]\le \E(a+bH)_+
                           =\tfrac12(a+\sqrt{a^2+b^2}).
\]
The last equality follows by integration from $-a/b$ for $b>0$ and directly at zero. Bound the integral of $(1-v)\sqrt{(1-v)^2+4sl^2|\nabla v|^2}$ by Cauchy--Schwarz.
\end{proof}

\begin{lemma}\label{N:mix}
There is a positive random variable $h$ with
\[
 \E h^{-2j}=\frac{\Gamma(2-j)\Gamma(1+q/2)}{\Gamma(1+q/2-j)}
                       \qquad(j=\pm\tfrac12)
\]
such that for $t>0$,
\[
 -E_0(B,\sqrt t)\le \E_h\int B_s\left(
                    \sqrt{\frac{q-1}{q t s h^2 r}}\right)\dd\rho(r).
\]
\end{lemma}
\begin{proof}
We follow the chord average and scale mixture of \cite[Lemma 5.1]{NMeans}. On each frequency chord parallel to the displacement $z$ of Lemma~\ref{N:weighted}, with half-length $h$, the contributions to $W_{q-1}(z)$ and $J_{q-1}$ are $h^2 W_1(|z|/h)$ and $h^2\pi/2$ by scaling. Lines missing the ball contribute zero. Thus integrate Lemma~\ref{N:scalar} with weights proportional to $h^2$ on the perpendicular unit ball in $q-2$ variables. Here $h^2$ has beta law with parameters $2,(q-2)/2$ for $q>2$, and $h=1$ for $q=2$, giving the stated moments. Average the bound in Lemma~\ref{N:weighted} over the $q$ coordinate axes. Concavity of $w\mapsto w/(w+r)$ permits replacing $|\xi_\perp|^2$ by $(q-1)|\xi|^2/q$ at fixed $h,r$. Substitution proves the claim. Before this averaging the same bound holds with $|\xi|^2$ replaced in $B_s$ by $|\xi_\perp|^2$ for a fixed axis, and the argument multiplied by $\sqrt{q/(q-1)}$.
\end{proof}

\section{The error after separation}

We work at $k=1$ from now on. This suffices since dilation by $k$ scales the volume by $k^d$, the eigenvalues by $k^{-2}$ and $D_{kU}(t)=k^dD_U(t/k^2)$. Set $s=d/12$ and for every subproduct $V$ write $z_V=D_V(s)/|V|$. For $U=A\times B$ of total dimension $d=p+q$ write
\[
     x=z_A,\quad y=z_B,\quad
     \Delta=\frac{E_0(U,1)}{|U|}=1-\frac{N_U(1)}{L_d|U|}.
\]
The Dirichlet eigenvalues on a product are all pairwise sums with multiplicity. Indeed smooth compact tensors are dense in the product form domain by convolution with product mollifiers and approximation by Riemann sums. Testing the product eigenfunctions on those tensors gives the eigenvalue assertion by the completeness of the tensor basis.

\begin{proposition}\label{N:prop:balance}
If $p=\dim A\ge1$ and $q=\dim B\ge2$, then
\begin{equation}\label{N:balance}
       \Delta\ge x-14.9\, (1-x)\frac{d}{d-x}\, y .
\end{equation}
\end{proposition}

\begin{proof}
For $t_i=1-\lambda_i(A)>0$ put $l_i=\sqrt{(q-1)/(q t_i s h^2 r)}$ using the measure $\rho$ and the law of $h$ in Lemma~\ref{N:mix}. Use the moments and the measure
\[
 M_j=\frac{L_q}{L_d |A|}\sum_{t_i>0}t_i^{q/2-j},\qquad
 \int f\dd\mu=\frac{L_q}{L_d |A|}\sum_{t_i>0}t_i^{q/2}\E_h\int f(l_i)\dd\rho(r).
\]
By separation and Lemma~\ref{N:mix},
\begin{equation}\label{N:sum}
        1-\Delta\le M_0+\frac1{|B|}\int B_s(l)\dd\mu .
\end{equation}
Set $R=(1-x)d/(d-x)$ and put $a=R^{-1}\int l\dd\mu$, $b=R^{-1}\int l^{-1}\dd\mu$. We prove
\begin{equation}\label{N:mom}
 M_0\le1-x,\qquad (a^2,ab)\le
 \begin{cases}
    (691,52)& q\ge3,\\
    (610,74)& q=2
 \end{cases}
\end{equation}
with componentwise bounds.

Indeed $L_q L_{q/2,p}=L_d$, so \eqref{N:heat} gives the first bound. For $j=\pm1/2$ with $q/2-j\ge1$ apply \eqref{N:heat} at order $q/2-j$ to obtain
\[
 M_j\le R\frac{\Gamma(1+q/2-j)}{\Gamma(1+q/2)}
                \frac{\Gamma(1+d/2)}{\Gamma(1+d/2-j)}.
\]
The time in that estimate is $(d-2j)/12$. At $j=-1/2$ monotonicity of the loss suffices. At $j=1/2$ let $\Lambda$ have the spectral law of $H_A$ in the normalized constant function, meaning the mass of an eigenvalue is the squared length of the projection of $|A|^{-1/2}\1$ onto its eigenspace. Then $u=(1+s\Lambda)^{-1}$ has mean $1-x$, so
\[
   1-D_A((d-1)/12)/|A|=\E\frac{d\cdot u}{d-1+u}\le R
\]
by concavity.

Put $a_0=\sqrt{3\pi/2}\,m_-$ and $b_0=\sqrt{3\pi/32}\,m_+$. Substitution of the moments of $h$ cancels both gamma ratios involving $q$. For $q\ge3$ this gives
\[
 a\le a_0\sqrt{\frac{q-1}q}\sqrt{\frac2d}
                 \frac{\Gamma(1+d/2)}{\Gamma((d+1)/2)},\qquad
 b\le b_0\sqrt{\frac q{q-1}}\sqrt{\frac d2}
                 \frac{\Gamma(1+d/2)}{\Gamma((d+3)/2)}.
\]
The bound on $b$ also holds at $q=2$. The normalized gamma factors including $\sqrt{2/d}$ and $\sqrt{d/2}$, respectively, are bounded by $\sqrt{1+1/d}$ and one by log convexity and recurrence. Their product is at most one by log convexity. Since $q\le d$ this gives $a^2\le a_0^2<691$, $ab\le a_0b_0<52$ using $\pi<22/7$.

At $q=2$ put $h_0=1/d$. Since $\sqrt t\le(t+h_0)/(2\sqrt{h_0})$, summing and including all modes up to the raised energy gives
\[
 M_{1/2}\le\frac{\sqrt d}2(1+h_0)^{d/2}
               \left(1-\frac{D_A(s/(1+h_0))}{|A|}\right)
          \le\tfrac12\sqrt{d\ee}\,R.
\]
The last step uses $s/(1+h_0)\ge(d-1)/12$. Now $h=1$, so $a\le\sqrt{\ee/\pi}\,a_0$. Thus $a^2\le(3\ee/2)m_-^2<610$ and $ab\le\sqrt{2\ee/\pi}\,a_0 b_0<74$ by the bound on $b$. This proves \eqref{N:mom}.

Lemma~\ref{N:joint} and Cauchy--Schwarz, using $\sqrt l$ as one factor in the integral of the square root and $\mu((0,\infty))=mM_0\le mR$, give
\[
       \int B_s(l)\dd\mu\le
          \frac{R}{2}\left(mF+\sqrt{abF^2+4a^2 FG}\right).
\]
For either pair $(P,Q)$ in \eqref{N:mom}, $K=29.8$ and $t\ge0$,
\[
             m+\sqrt{Q+4Pt}\le K(1+t).
\]
Indeed $\sqrt u\le Ku/(4P)+P/K$ and $(1-Q/(4P))K^2-mK-P>15$ in both cases by multiplication. Apply this at $t=G/F$ with the zero case by continuity. Use $F+G=y|B|$ and $K/2=14.9$ in \eqref{N:sum} to obtain \eqref{N:balance}.
\end{proof}

\section{A product with no assumptions on the factors}

In the setting of Theorem~\ref{N:th:many}, use independent $\Lambda_i$ with the spectral laws of the normalized constant functions on $U_i$, as in Proposition~\ref{N:prop:balance}. For a subproduct $V$, separation gives
\[
     1-z_V=\E\frac{1}{1+\sum_{i\text{ in }V} s\Lambda_i}.
\]
It follows that
\begin{equation}\label{N:odds}
     \frac{z_V}{1-z_V}\ge
                \sum_{i\text{ in }V}\frac{z_{U_i}}{1-z_{U_i}}.
\end{equation}
Indeed the reciprocal inside the expectation is
$(1+\sum_i (R_i^{-1}-1))^{-1}$ with $R_i=(1+s\Lambda_i)^{-1}$. Holding all other variables fixed gives the concave function $R_i/(1+cR_i)$ with $c\ge0$. Use Jensen in each independent variable. Also $z_{A\times B}\le z_A+z_B$ by subadditivity of $u/(1+u)$ on $u\ge0$.

\begin{proof}[Proof of Theorem~\ref{N:th:many}]
If at least two factors are one-dimensional, their product satisfies \polya's bound. In fact each open set on the line is a disjoint union of intervals and the rectangle estimate follows by covering the positive lattice points in the frequency ellipse by the preceding unit squares inside the positive quadrant. Summing over the rectangles gives the bound including ties. Apply the first assertion of Theorem~\ref{N:th:two}, proved independently below, with this pair as first factor.

Suppose first that all dimensions are at least two. Choose $B$ with smallest $y=z_B$, and let $A$ be the remaining product, $x=z_A$. The choice of $B$ implies $y\le x$, so $z_U\le x+y\le2x$ and by \eqref{N:odds}
\[
          \frac{x}{1-x}\ge (n-1)\frac{y}{1-y},
             \qquad (1-x)y\le\frac{x}{n-1+x/(1-x)}
                                  \le\frac{x}{n-1+x}.
\]
Since $d\ge32$ and $14.9(1+x/31)\le0.998(15+x)$ for $0\le x\le1$, \eqref{N:balance} gives
\[
          \Delta\ge x-\frac{14.9(1+x/31)x}{15+x}
                      \ge0.002 x\ge\frac1{1000}z_U .
\]

For exactly one line factor, now denote this factor by $B$ and the remaining product by $A$, of dimension $p\ge30$. Applied within $A$ at any frequency $\sqrt t$, the preceding split gives
\[
 \frac{E_0(A,\sqrt t)}{|A|}\ge u\left(1-\frac{14.9(1+u/29)}{14+u}\right)
             \ge -0.065\frac{D_A(p/(12t))}{|A|},
\]
where $u$ is the loss fraction of the factors left after removing the least-loss one at time $p/(12t)$. Indeed $14.9(1+u/29)\le1.065(14+u)$ and $u\le D_A(p/(12t))/|A|$. Set $s=(p+1)/12$. For $0<t\le1$ spectral calculus and \eqref{N:heat} give
\[
               D_A(p/(12t))\le D_A(s)/t\le E_1(A,1)/t .
\]
Lemma~\ref{N:line} below therefore gives $\Delta\ge x/10$. In the opposite order, sum the preceding count bound on $A$ over $t=1-\lambda_j(B)>0$. The normalized residual moments of orders $p/2,p/2-1$ with prefactor $L_p/(L_d|B|)$ are at most $1-y,d/p$ by \eqref{N:heat}, since both orders are at least one. Hence $\Delta\ge y-0.065(d/p)x$. Add eleven copies of $\Delta\ge x/10$ to this bound and divide by twelve. As $d/p\le31/30$, this gives $\Delta\ge(x+y)/12\ge z_U/12$.
\end{proof}

\section{Stability under a small excess}

We first give a common estimate for the two uses of a line factor. It adapts the integral argument of \cite[Section 6]{NMeans}.
\begin{lemma}\label{N:line}
Let $q=1$, $p\ge2$, $\beta=p/2$, $F=E_1(A,1)$ and $d_A(t)=L_p |A|t^\beta-N_A(t)$. If for $0<t\le1$,
\[
              d_A(t)\ge-\theta L_p F t^{\beta-1}
\]
with $0\le\theta\le0.004$, or with $0\le\theta\le0.065$ and $\beta\ge15$, then $\Delta\ge x/10$.
\end{lemma}
\begin{proof}
Separation and the interval bound give $\Delta\ge E_{1/2}(A,1)/|A|$. From \eqref{N:heat} with auxiliary time $(p+2)/12$, at $0<t\le1$,
\[
 J(t):=\int_0^t d_A(v)\dd v
    = L_{1,p}t^{\beta+1}E_1(A,\sqrt t)
                \le 7t^\beta L_{1,p} F.
\]
Thus on $[t_0,1]$, $t_0=\exp(-3/\beta)$, the integral of $d_A$ is at least $(1-7\ee^{-3})L_{1,p}F$. Integrate the nonnegative function $d_A(t)+\theta L_p F t^{\beta-1}$ against $1/(2\sqrt{1-t})$, using the lower bound $\sqrt\beta/(2\sqrt3)$ for the weight on this interval. Subtract the full added term and use the beta integral to get
\[
 E_{1/2}(A,1)\ge F\left(
    \frac{(1-7\ee^{-3})\sqrt\beta}{2\sqrt3}
          \frac{L_{1,p}}{L_{1/2,p}}
             -\theta\frac{\beta+1/2}{\beta}\right) .
\]
By Cauchy--Schwarz on the unit ball the average of $\sqrt{1-|\xi|^2}$ is at most the square root of the average of $1-|\xi|^2$. Hence $L_{1,p}/L_{1/2,p}\ge1/\sqrt{\beta+1}$. Using $\ee^3>20$, the bracket exceeds $1/10$ in both cases by substitution of the smallest permitted $\beta$ and largest $\theta$. Finally $F\ge D_A(s)$ by \eqref{N:heat} and monotonicity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{N:th:two}]
At unit frequency $X=|U|x$, $Y=|U|y$. When $p,q\ge2$, the coefficient of $y$ in \eqref{N:balance} is below 15 since $(1-x)d/(d-x)\le1$. Using both orders proves the last assertion.

Suppose the premise in \eqref{N:near} holds. Write $\eta=1/2000$, or $\eta=0$ under the non-strict \polya\ premise. By \eqref{N:heat} at order one, at $0<t\le1$ we have
\[
 N_A(t)\le L_p t^{p/2}\left(|A|+
               \eta\left(1+\frac{6(p+2)}{dt}\right)D_A(s)\right).
\]
Sum on $t=1-\lambda_j(B)>0$. The leading sum costs at most $L_d |U|(1-y)$ by \eqref{N:heat}. For the lower moment use
\[
       \frac{L_p}{L_d |B|}\sum_{t>0} t^{p/2-1}\le \ee d/p.
\]
Indeed $N_B(v)\le\ee L_q |B|v^{q/2}$ by bounding the count by the first Riesz sum at $v(1+2/q)$ divided by $2v/q$ and using \eqref{N:heat}. This gives $(1+2/q)^{q/2}\le\ee$. Integrate the count bound to order $p/2-1$, using it directly at order zero. The factor $d/p$ is $L_{p/2-1,q}/L_{p/2,q}$. Hence
\[
          \Delta\ge y-(1+6\ee(p+2)/p)\eta x\ge y-34\eta x.
\]
For $q\ge2$, add 16 copies of this inequality to $\Delta\ge x-15y$ and divide by 17. This gives $17\Delta\ge(1-544\eta)x+y$, as needed.

For $q=1$ use $E_1(A,\sqrt t)\le 7E_1(A,1)/t$ from \eqref{N:heat} at auxiliary time $(p+2)/12$. Lemma~\ref{N:line} applies with $\theta=7\eta$. Adding ten times $\Delta\ge x/10$ to $\Delta\ge y-34\eta x$ and dividing by eleven proves the two claims also in this case.
\end{proof}

\section{An explicit scale for thin products}

\begin{proof}[Proof of Theorem~\ref{N:th:thin}]
Scale to $k=1$, since $h(A)$ and $P_e(B)/|B|$ both scale as inverse lengths. Let $v$ minimize the loss on $A$ at $s=d/12$. Then $0\le v\le1$ and $2v-v^2\in W^{1,1}_0(A)$ by the chain rule, density and finite volume. Thus
\[
 |A|x\ge 2\sqrt s\int_A(1-v)|\nabla v|
     \ge \sqrt s\,h(A)\int_A (2v-v^2)
     \ge \sqrt s\,h(A)|A|(1-x),
\]
using $\int_A v=|A|(1-x)$.

In the notation of Proposition~\ref{N:prop:balance}, keep the axis $e$ in the proof of Lemma~\ref{N:mix}. Denote by $B_s^\perp(l)$ the same Fourier integral as $B_s(l)$ with $|\xi_\perp|^2$ in the multiplier in place of $|\xi|^2$. We obtain in place of \eqref{N:sum}
\[
 1-\Delta\le 1-x+\frac1{|B|}\int B_s^\perp\left(l\sqrt{q/(q-1)}\right)\dd\mu(l).
\]
Take $Z$ in $e^\perp$ conditionally Gaussian with covariance $2sl^2 T I$ for a unit exponential variable $T$. As in the proof of \cite[Lemma 5.1]{NMeans}, Plancherel gives
\[
 B_s^\perp(l)=\tfrac12\E|B\triangle(B+Z)|
            \le \tfrac12 l\sqrt{s}\,P_e(B).
\]
Indeed on each section $S$ of finite perimeter and volume, the translation difference in measure is at most $\int|Z\cdot n|\,\dd|D\1_S|$ by mollification and the fundamental theorem of calculus, with $n$ the unit polar vector of the distributional derivative. Every unit projection of $Z$ in $e^\perp$ has mean absolute value $l\sqrt{s}$ by the Gaussian integral and $\E\sqrt T=\sqrt\pi/2$. Average on each section and integrate in height.

Use $\int l\,\dd\mu=Ra$ and \eqref{N:mom}. The coefficient $\tfrac12\sqrt{q/(q-1)}\,a\,d/(d-x)$ is bounded by $(3/4)\sqrt{1220}$ at $q=2$ and by $(2/3)\sqrt{(3/2)691}$ at $q\ge3$, both below 28. Thus
\[
  \Delta\ge x-28(1-x)\sqrt s\,P_e(B)/|B|\ge x/8 .
\]
Finally $h(A)\ge p(\omega_p/|A|)^{1/p}$ by coarea and the Euclidean isoperimetric inequality, including for $p=1$. The same isoperimetric inequality on the sections gives $P_e(B)>0$. Use $h(aA)=h(A)/a$ for the stated scale.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}